\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,microtype}
\usepackage{etoolbox,url}
\usepackage{authors}

\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue}

\graphicspath{{figures/}}
\numberwithin{equation}{section}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newcommand{\KHI}{\mathit{K\!H\!I}}
\newcommand{\SHI}{\mathit{S\!H\!I}}
\newcommand{\HFK}{\widehat{\mathit{H\!F\!K}}}
\newcommand{\bbc}{\mathbb C}
\newcommand{\bbz}{\mathbb Z}
\newcommand{\calf}{\mathcal F}
\newcommand{\bmx}{\mathbf x}
\newcommand{\bmy}{\mathbf y}
\newcommand{\bmalpha}{\boldsymbol\alpha}
\newcommand{\bmbeta}{\boldsymbol\beta}
\newcommand{\ind}[2]{\mathbf 1_{\{#1\in #2\}}}
\newcommand{\bd}{\partial}
\newcommand{\incl}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}

\title{On the top and next-to-top terms of instanton knot homology}
\date{}
\author{Jiajun Wang}
\address{LMAM, School of Mathematical Sciences, Peking University, Beijing, 100871, P. R. China}
\email{wjiajun@pku.edu.cn}

\begin{document}

\maketitle

\begin{abstract}
Let $K\subset S^3$ be a nontrivial knot of Seifert genus $g$.
We prove that the dimension of instanton knot homology in
Alexander grading $g-1$ is at least its dimension in grading $g$.
As an application, we show that the unreduced singular instanton knot homology $I^\sharp(S^3,K;\bbz)$ has $2$-torsion for every nontrivial knot.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $K\subset S^3$ be a knot of Seifert genus $g$. Write
$H_j=\KHI(S^3,K,j)$. We take ranks and dimensions over
$\bbc$ unless otherwise specified. By Kronheimer and Mrowka
\cite[Proposition~7.16]{KM}, the highest Alexander grading
with $H_j\ne0$ is $g$. We call $H_g$ and $H_{g-1}$ the
\emph{top term} and the \emph{next-to-top term}, respectively.

For a nontrivial fibered knot, $\dim H_g=1$. Baldwin and
Sivek \cite[Theorem~1.7]{BS} proved that $H_{g-1}\ne0$ in
this case. Bhat, Li and Ye
\cite[Proposition~1.10 and Corollary~1.11]{BLY} gave a
criterion for $H_{g-1}\ne0$ and applied it to knots of
unknotting number one.

In knot Floer homology, Sivek asked whether the next-to-top
term has rank at least that of the top term for every
nontrivial knot \cite[Question~1.13]{BV2790}. We answered this question affirmatively in \cite[Corollary~1.2]{W} .
In the present paper, we prove the corresponding inequality in instanton knot homology.

\begin{thm}\label{thm:main}
Let $K\subset S^3$ be a nontrivial knot of Seifert genus $g$. Then
\begin{equation}\label{ineq}
 \dim\KHI(S^3,K,g-1)\ge\dim\KHI(S^3,K,g).
\end{equation}
\end{thm}

Li and Ye \cite[Theorem~3.20]{LYlarge} constructed two spectral
sequences from $\KHI(S^3,K)$ to the framed instanton homology
of $S^3$. Our main result concerns their first differentials
$d_\uparrow$ and $d_\downarrow$, which raise and lower the
Alexander grading by one, respectively. Put $T=H_{-g}$ and
$N=H_{1-g}$, and write
$$
 P=d_\uparrow|_T\colon T\longrightarrow N,\qquad
 Q=d_\downarrow|_N\colon N\longrightarrow T.
$$

\begin{thm}\label{strong}
Let $K\subset S^3$ be a nontrivial knot. Then
\begin{equation}\label{both}
               \dim T\le \rk P+\rk Q\le\dim N.
\end{equation}
\end{thm}

By Alexander symmetry \cite[Remark~3.11]{BS},
Theorem~\ref{strong} implies Theorem~\ref{thm:main}. It also bounds
the rank of each first differential on the whole group.

\begin{cor}\label{nonzero}
For every nontrivial knot $K\subset S^3$ of genus $g$,
$$
   \rk d_\uparrow=\rk d_\downarrow\ge\dim\KHI(S^3,K,g).
$$
\end{cor}

Corollary~\ref{nonzero} answers the instanton part of
\cite[Question~1.13]{BLY}. Bhat, Li and Ye
\cite[Question~1.1]{BLY} also asked whether
$I^\sharp(S^3,K;\bbz)$ has $2$-torsion for every nontrivial
knot. Li and Ye \cite[Propositions~1.5--1.6]{LYtorsion}
proved this for genus-one knots with nontrivial Alexander
polynomial and for knots of unknotting number one.
Bhat, Li and Ye \cite[Theorem~1.2]{BLY} proved it for
fibered knots. For an abelian group $G$ put
$G[2]=\{x\in G\mid 2x=0\}$.

\begin{cor}\label{torsion}
Let $K\subset S^3$ be a nontrivial knot of genus $g$. Then
$$
   \dim_{\mathbb F_2} I^\sharp(S^3,K;\bbz)[2]
       \ge c_g\dim_{\bbc}\KHI(S^3,K,g),\qquad
   c_g=\begin{cases}1&g=1,\\2&g\ge2.\end{cases}
$$
In particular, $I^\sharp(S^3,K;\bbz)$ has $2$-torsion for any nontrivial knot $K$ in $S^3$.
\end{cor}

The proof of Theorem~\ref{strong} combines the comparison on a common Heegaard diagram \cite[Sections~5--6]{W} with the mixed cube of Baldwin, Li, Sivek and Ye \cite{BLSY}. Throughout we cite the first version of \cite{BLSY}.

There is a short proof of Theorem~\ref{thm:main} following from the rank
inequality \cite[Corollary~1.2]{W}. Indeed, the solution \cite[Theorem~1.3]{Jia} of Kronheimer and Mrowka's
conjecture \cite[Conjecture~7.25]{KM} implies that the Alexander-graded spectral sequence of
\cite[Theorem~1.6]{BLSY} collapses. This proof is given at the end of Section~\ref{sec:proof}. We remark that Theorem~\ref{thm:main} is not enough to establish Corollary~\ref{torsion}.

To obtain a proof independent of \cite{Jia}, we combine the argument \cite{W} with the mixed cube of Baldwin, Li, Sivek and Ye \cite{BLSY}. This approach also yields the stronger result in Theorem~\ref{strong}, which implies Corollary~\ref{torsion}.

The paper is organized as follows. In Section~\ref{page} we construct two doubly pointed Heegaard
diagrams for the two orientations of $K$ from a common singly
pointed diagram. In Section~\ref{sec:region} we recall the
instanton differential of \cite{BLSY} and describe the Alexander
filtration on each diagram. In Section~\ref{sec:one} we show
that the first differentials of these filtrations have the same
ranks in each Alexander grading as $d_\downarrow$ and
$d_\uparrow$, respectively. In Section~\ref{disk} we define an inclusion on the first diagram
and a projection on the second. We show that their ranks on
homology can be computed on the common diagram. We use this
comparison in Section~\ref{sec:proof} to prove Theorem~\ref{strong}.
In Section~\ref{sec:app} we prove Corollaries~\ref{nonzero}
and~\ref{torsion}.

In Appendix~\ref{app:blsy} we give alternative proofs of the results
of \cite{BLSY} on the mixed cube and partial fillings used in this
paper. We also prove the nonvanishing of the coefficients of
elementary bigons and rectangles in the setting of
Section~\ref{sec:region}.

\subsection*{AI declaration}

OpenAI Codex was used to cross-review and update the paper. Codex further developed alternative proofs of several results used in this paper, paying particular attention to the compatibility of the higher maps on common signed faces. Appendix~\ref{app:blsy} was generated entirely by GPT-6.3 Astra.

\section{Two positions of the knot on a Heegaard surface}\label{page}

We adapt the diagrams in \cite[Sections~2 and~5.1]{W}
for $(S^3,K)$ and $(-S^3,K)$. We keep the order
$(\bmbeta,\bmalpha)$ fixed and use two positions of the seam
to obtain the two orientations of $K$ in $S^3$.

\subsection{The page and its complement}

Let $S$ be a Seifert surface of minimal genus $g$. We use the
construction of Baldwin and Vela-Vick \cite[Section~2]{BV2790}
and Binns and Wan \cite[Section~3]{BW3113}. Cut the knot exterior
along $S$ and denote the resulting sutured manifold by $M_S$.
Its boundary is
$$S_-\cup(\bd S\times[-1,1])\cup S_+ .$$
Here $S_\pm$ are the two copies of $S$. Cutting the boundary
torus along the longitude gives the intervening annulus, with
the interval factor cut from a meridian.

Take a balanced sutured diagram for $M_S$ with suture
$\bd S\times\{0\}$ \cite[Propositions~2.13--2.14]{J1247}.
Let $C$ be its Heegaard surface. It has one boundary component.
We call the attaching circles of this diagram the \emph{exterior
circles}. Compressing $C$ on either side gives the corresponding
copy of $S$ with a collar of its boundary. Thus if $C$ has
genus $g+k$, there are $k$ exterior circles on each side.

To recover $S^3$, put back a neighborhood of $S$. View it as
$F\times[-1,1]$, with each interval over $\bd F$ collapsed to
a point, where $F$ is a copy of $S$. In a meridian disk this
neighborhood occupies a sector about a radius. Extending the
annular collar of $M_S$ through the complementary sector brings
$\bd C$ to the center of the disk. The middle copy of $F$
therefore closes up $C$ to give the surface
$$
          \Sigma=C\cup_{\bd C=\bd F}F,\qquad
          \operatorname{genus}(\Sigma)=2g+k .
$$
Here the boundary identification reverses orientation. We call
$F$ the \emph{page} and $\bd F=K$ the \emph{seam}. Attach the
$\beta$ handles at the lower end of the Heegaard product and the
$\alpha$ handles at the upper end. After compression along the
exterior disks each side is a thickening of $F$. To cut it into
a ball we use the product disks over a system of $r=2g$ arcs
cutting $F$ into a disk.

Choose the arcs $a_1,\ldots,a_r$ to be the co-cores of the bands
in a presentation of $F$ by a disk and $g$ interleaved pairs of
bands. Reading the subscripts of the endpoints against the
boundary orientation gives
\begin{equation}\label{eq:word}
     1\,2\,1\,2\mid3\,4\,3\,4\mid\cdots\mid(r-1)\,r\,(r-1)\,r .
\end{equation}
The four entries belonging to a pair of bands form a \emph{block}.
On each compressed face isotope the arcs, relative to their
endpoints, off the disks left by compression. They then lift to
arcs on $C$ missing the exterior circles on that side. Joining
the lifts to the arcs on $F$ gives the boundaries of the product
disks. We call these the \emph{page circles}. We may move the
ends of the lifts in small disjoint intervals when separating
the two systems on $F$.

\subsection{A common diagram}\label{subsec:crossings}

Take disjoint strips about the $a_i$ and extend each end a short
distance into $C$. We call the two extensions \emph{tabs}.
On $F$ take $\alpha_i$ along $a_i$ and $\beta_i$ along a pushoff
$b_i$ obtained by moving both ends in the positive boundary
direction. The strands meet once, at $c_i$. In each tab introduce
a pair of crossings by an isotopy. In oriented strip coordinates
the two strands are graphs, and from left to right the crossings
and their signs are
$$
\begin{array}{c|ccccc}
      &u_i&v_i&c_i&d_i&e_i\\ \hline
 \text{sign}&+&-&+&-&+
\end{array}
$$
The sign is that of the derivative of the relative height
$y_\beta-y_\alpha$. The crossings $c_i,d_i$ bound an empty
bigon $B_i$. Put $w$ in the cut disk away from the strips.
This singly pointed diagram, with the seam forgotten, is the
\emph{common diagram}.

\begin{figure}[!ht]
\centering
\includegraphics[page=1,width=.88\linewidth]{figures/hexagon/instanton-diagrams.pdf}
\caption{The two positions of the seam in one strip. The solid
vertical lines enclose $c_i$ and the dashed lines enclose $d_i$.
The open circles mark the three bigons used in Section~\ref{disk}.
The point in $B_i$ can be moved towards either corner.}
\label{fig:five}
\end{figure}

Keep the attaching circles fixed. Move the seam from the
solid lines to the dashed lines in Figure~\ref{fig:five}. The
left segment passes $c_i$ and the right segment passes $d_i$.
Taper the motion to the identity near the sides of the strip.
Doing this in all the strips gives an isotopy of the seam and page fixing $w$. The new page contains $d_i$ in
place of $c_i$. Its left tab contains $u_i,v_i,c_i$ and its
right tab contains $e_i$.

The order of the strands has reversed at both ends of the page.
Thus $\beta_i$ now gives the core arc $a_i$ and $\alpha_i$ its
positive pushoff $b_i$. Each new core crosses its strip once.
Identifying the two pages by the isotopy, we recover the
original cut system up to isotopy with endpoints free on the
boundary. Off the strips the lifted arcs in $C$ stay fixed.
The two choices are as follows.
$$
\begin{array}{c|ccc}
 &\alpha_i\cap F&\beta_i\cap F&\text{distinguished crossing}\\ \hline
 \text{first position}&a_i&b_i&c_i\\
 \text{second position}&b_i&a_i&d_i
\end{array}
$$
In the common diagram each distinguished crossing has a bigon
on either side, as required in Section~\ref{disk}.

\subsection{The two sweeps and the basepoints}\label{subsec:sweep}

In each position we keep the core arcs fixed and move the
pushoffs. Call their ends the \emph{stationary legs} and the
\emph{moving legs}, respectively. Number each family from $1$
to $4g$ in the order \eqref{eq:word}.

On the page side of the seam choose a collar with coordinates
$(x,s)\in\mathbb R/(4g+1)\bbz\times[0,1]$, with the seam at
$s=1$ and $dx\wedge ds$ positive. Put the stationary legs at
$x=1,\ldots,4g$. For $0<\eps<1/4$ the moving legs start at
$x=j-\eps$. Choose
$0<\rho_1<\cdots<\rho_{4g}<1-\eps$ and replace the $j$th
moving leg by the graph
$$
                  x_j(s)=(1-s)(j-\eps)+s\rho_j .
$$
On the $C$ side return the legs to their original positions
before reaching the crossings in the tabs. Round the corners.
The graphs stay in order, so this is an isotopy of one attaching
system, which we call a \emph{sweep}. It misses $x=0$ and fixes
a neighborhood of every crossing in Figure~\ref{fig:five}.
On its way to the seam the $j$th moving leg crosses precisely
the stationary legs of index less than $j$, in decreasing order.
Conversely, the stationary leg of index $i$ meets the moving
legs of indices $i+1,\ldots,4g$ in increasing order, since
the graphs are disjoint.

Bring $w$ to the seam along $x=0$. Place $z$ on the seam so
that the endpoints and basepoints occur in the order
$$
     0=x(w)<\rho_1<\cdots<\rho_{4g}<x(z)<1<\cdots<4g .
$$
Let $\gamma$ be the arc from $w$ to $z$ in the direction of
increasing $x$ and let $\gamma'$ be the complementary arc.
Figure~\ref{fig:annuli} shows both collars for $g=1$.
For example, the fourth moving leg crosses stationary legs
$3,2,1$ successively before reaching $\gamma$. For any $g$ the
circles met by the two arcs are as follows.
$$
\begin{array}{c|cc}
 &\gamma&\gamma'\\ \hline
 \text{first diagram}&\beta&\alpha\\
 \text{second diagram}&\alpha&\beta
\end{array}
$$
\begin{figure}[!ht]
\centering
\includegraphics[page=2,width=.93\linewidth]{figures/hexagon/instanton-diagrams.pdf}
\caption{The two sweeps for $g=1$. The outer circle is the seam,
with $x$ increasing clockwise. The numbers label the stationary
legs. The arrow in each diagram follows the arc from $w$ to $z$
on the $\alpha$ side.}
\label{fig:annuli}
\end{figure}

Indeed, $\gamma$ meets exactly the moving legs, whereas
$\gamma'$ meets exactly the stationary legs. Push each arc
into the handlebody whose attaching circles it misses. Their
union is isotopic to the seam. Return $w$ along $x=0$ to the
cut disk.

After removing a ball about $w$, orient the vertical arc at
$z$ from the positive face to the negative face as in
\cite[Section~2.2]{BLSY}, hence from the $\alpha$ face to the
$\beta$ face. To go from $w$ to $z$ on the $\alpha$ side we therefore
follow $\gamma$ in the first diagram and $\gamma'$ in the
second, traversing the seam in opposite directions. The completed knots
have opposite orientations in $S^3$. Denote the first by $K$
and orient $S$ so that $\bd S\cdot m_z=1$ in the first diagram
with the convention of \cite[(3.3)]{BLSY}.

\subsection{Disk regions}

We make one further choice on $C$, common to all three diagrams.
We require each $\alpha$ circle to meet each $\beta$ circle on
$C$. To see that this can be arranged, cut $C$ along the exterior
circles of one system and then along its lifted arcs. Capping the
scars of the circles would give the page cut open along its arc
system, hence a disk. Leaving the scars uncapped still gives a
connected surface. We can therefore run a finger of any strand
to a strand of the other system without crossing its own system.
We allow crossings with other strands of the opposite system.
Make these moves away from the tabs and the collar, keeping all
previously chosen intersections.

The attaching graph is now connected. The two systems span
$H_1(\Sigma)$ since the ambient manifold is a homology sphere.
Consequently each component of the complement of a regular
neighborhood of the graph is a disk. Indeed, a component of
positive genus would contain a nonseparating curve disjoint
from the graph. If a component had several boundary circles,
any one of them would be nonseparating since the neighborhood
is connected. Either curve would have zero intersection with
all of $H_1(\Sigma)$, a contradiction.

\section{The instanton differential and the Alexander grading}\label{sec:region}

We recall the differential of Baldwin, Li, Sivek and Ye
\cite{BLSY} on the vector space generated by a singly pointed
diagram. We first keep a variable for each region disjoint from
the basepoint. Setting some of these variables equal to zero
computes the dimensions for the corresponding partial fillings
(Lemma~\ref{special}).
For each diagram of Section~\ref{page} we then use the variable
at $z$ to recover the Alexander filtration.

\subsection{The diagram and its regions}

Consider a singly pointed diagram $\mathcal H$ of $S^3$,
with basepoint $w$. We assume that the attaching graph is connected and cellular,
that is, its complementary regions are disks. Remove a small disk about $w$.
This gives a diagram for a sutured ball $M$. For every region
other than the $w$-region take an interior point $p_i$. Removing
small disks at these points leaves a regular neighborhood of the
attaching graph, so no preliminary product disk decomposition in
\cite[Section~2.2]{BLSY} is needed. Let $T_i=p_i\times[-1,1]$ be
the vertical arc, completed to the two boundary faces as in
\cite[Section~2.2]{BLSY}. Orient each arc from the positive to the
negative face and let $m_i$ be its oriented meridian. The meridians
freely generate the first homology of the arc exterior. Indeed,
in the exact sequence of the ball relative to the exterior, the
boundary map sends the classes of transverse disks to the
meridians and is an isomorphism.

For any two generators there is a unique integral domain $E_{\bmx\bmy}$
with $n_w=0$ from $\bmx$ to $\bmy$. Indeed, the obstruction lies in
$H_1(S^3)$ and the ambiguity in $H_2(S^3)$. Since our first attaching
system is $\bmbeta$, the $\beta$ part of the boundary runs from
$\bmx$ to $\bmy$ \cite[(9.18)]{BLSY}. Put
$b_i(\bmx,\bmy)=n_{p_i}(E_{\bmx\bmy})$.
These numbers are additive in the sense that
$b_i(\bmx,\bmy)+b_i(\bmy,\mathbf z)=b_i(\bmx,\mathbf z)$
for any third generator $\mathbf z$.

Let $\mathcal R$ index the regions other than the $w$-region. For
$J\subseteq\mathcal R$, let $M(J)$ be the sutured manifold obtained
by drilling the arcs $T_i$ for $i\in J$ and adding a meridional
suture at each of them. In particular $M(\varnothing)=M$.
For simplicity we use the same notation for a region, its index
and its chosen point when the meaning is clear.

\subsection{The mixed cube}\label{subsec:mixed}

We use the mixed cube of \cite[Theorem~7.2 and
Construction~8.1]{BLSY} for the arcs $T_i$.
The vertices are indexed by
$\eps\in\{0,1\}^{\mathcal R}$. At a vertex we take the sutured
instanton homology of the exterior of all the arcs with sutures
depending on $\eps$. To specify these sutures, join the ends of the
arcs to the original suture by disjoint arcs on the two boundary
faces. Use these arcs for the band sums with the meridional sutures
and twist about $m_i$ with parameter $n_i+\eps_i$, as in
\cite[Section~3.3]{BLSY}. We take the integers $n_i$ sufficiently
large for all the fillings below.

There are two bypass maps $\psi_{i,+}$ and $\psi_{i,-}$ on an edge
in direction $i$. In the total complex the edge map is, up to the
cube sign,
$$
                      \psi_{i,+}+u_i\psi_{i,-} .
$$
Here $u_i$ is an indeterminate. We fix the representatives of the
bypass maps in the mixed cube throughout. The differential also has
terms across higher dimensional faces. A term with negative choices
in the directions of a subset $U$ carries the monomial
$\prod_{i\in U}u_i$. Setting all $u_i$ equal to zero gives the
all-positive complex. We use the model with zero differential at
each vertex. The all-positive complex has homology
$\SHI(M(\mathcal R))$ with a basis indexed by the Heegaard
generators
\cite[Section~2.2 and (7.7)]{BLSY}.

A properly embedded oriented surface without sphere components is
\emph{weakly admissible} if its boundary is transverse to the sutures
and every boundary component meets them. We use the doubled surface
gradings of \cite[Proposition~4.7]{TY}, as in
\cite[Definition~2.11 and Lemma~2.13]{BLSY}.

In the fully punctured diagram there is a disk
$\Delta_p$ for every intersection point $p$. Each such disk has
four intersections with the sutures. We orient it as in
\cite[Figure~2]{BLSY}. Its two possible grading labels are $-1,1$.
By \cite[(2.11)--(2.12)]{BLSY}, each generator $\bmx$ gives
a line with label $-1$ at its crossings and $1$ elsewhere.
Fix a nonzero vector on each line and let $X$ be the vector
space with this basis.

Choose weakly admissible surfaces $S_i$ in $M(\mathcal R)$
such that $\bd S_i$ crosses $m_i$ once positively and misses
all the other meridians. We give an explicit choice in
Appendix~\ref{subsec:coordinates}. Write $\ell_i$ for half
the doubled grading of $S_i$, with the integral origins on the
cube of \cite[Theorem~7.2]{BLSY}. A term with negative choices
in $U$ lowers $\ell_i$ by one for $i\in U$ and preserves it
for $i\notin U$. Thus the differential preserves the gradings
if we give $u_i$ degree one in coordinate $i$ and zero in the
other coordinates.

\subsection{The differentials for the partial fillings}\label{subsec:fillings}

Split the all-positive complex in each simultaneous grading
and transfer the mixed differential to $X$ over
$\bbc[u_i\mid i\in\mathcal R]$ as in
\cite[Constructions~8.1 and~9.1]{BLSY}. Write $\bd$ for the
differential obtained by setting all $u_i=1$.

All generators represent the same relative $\operatorname{Spin}^c$
structure on the sutured ball. With our order of the attaching
systems and the orientation of the meridians in
Appendix~\ref{subsec:coordinates}, the domain calculation in
Appendix~\ref{app:fillings} gives
\begin{equation}\label{relative-tangle}
          \ell_i(\bmx)-\ell_i(\bmy)=b_i(\bmx,\bmy).
\end{equation}
Compare \cite[Lemma~9.9]{BLSY}. Since $u_i$ has degree one
in the $i$th coordinate, every nonzero entry of the transferred
differential is
$$
          \bd_{\bmy\bmx}\prod_{i\in\mathcal R}u_i^{b_i(\bmx,\bmy)} .
$$
For $J\subseteq\mathcal R$ put
$$
 (\bd[J])_{\bmy\bmx}=
 \begin{cases}
  \bd_{\bmy\bmx}&\text{if }b_i(\bmx,\bmy)=0\text{ for every }i\in J,\\
  0&\text{otherwise}.
 \end{cases}
$$
Equivalently, set $u_i=0$ for $i\in J$ and $u_i=1$ otherwise.

\begin{lemma}\label{special}
We can choose one differential $\bd$ on $X$ with the following
properties.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item If $\bd_{\bmy\bmx}\ne0$, then the domain $E_{\bmx\bmy}$ is
nonnegative.
\item For every $J\subseteq\mathcal R$, $\bd[J]$ is a differential and
$$
                  \dim H(X,\bd[J])=\dim\SHI(M(J)).
$$
\item The equality in (ii) holds in the simultaneous gradings of
any prescribed finite collection of weakly admissible surfaces
in $M(\mathcal R)$ disjoint from the meridians $m_i$ for $i\notin J$.
On the right we use the induced surfaces in $M(J)$.
\end{enumerate}
The same choice works for all $J$ and all the collections
used below.
\end{lemma}

\begin{proof}
The first assertion follows from the monomial formula.
For (ii) and (iii) apply \cite[Theorem~8.7]{BLSY} with filling
set $\mathcal R\setminus J$. Include the prescribed surfaces
and the $S_i$ in the grading list. The shift vectors of
\cite[(7.2)]{BLSY} are linearly independent, since their
$S_i$ coordinates form $-2$ times the identity matrix.
There are only finitely many sets $J$ and surfaces used below,
so we may take the same twists and the same graded splitting
throughout.
\end{proof}

Appendix~\ref{app:fillings} gives another proof, including the
determination of the grading origins.

\subsection{The coefficient of an elementary bigon or rectangle}

We call a bigon or rectangle \emph{elementary} if it is a single
complementary region.

\begin{lemma}\label{small}
Suppose that $E_{\bmx\bmy}$ is an embedded elementary bigon or
rectangle away from $w$. In the rectangle case assume that the
two $\alpha$ sides lie on distinct circles, and likewise for the
two $\beta$ sides. Then $\bd_{\bmy\bmx}\ne0$.
\end{lemma}

We prove Lemma~\ref{small} in Appendix~\ref{app:small},
following the local calculation of \cite[Lemmas~10.4--10.5]{BLSY}.
Only the indicated region needs to be a bigon or rectangle.

\subsection{The corner rule}

In a strip where the two strands are graphs, call the two sectors
between the graphs \emph{inner} and the others \emph{outer}. At a
distinguished crossing the outer sectors are in the $w$-region.
Indeed, they can be joined to $w$ through the cut disk away from the
sweep. In the common diagram the same holds at all five crossings
by following the two sides of the strip.

For such a crossing $p$, let $s_p$ be its sign and put
$e_p(\bmx)=\ind{p}{\bmx}$. Denote the two inner sectors by $L_p,R_p$.
For every pair of generators the domain $E_{\bmx\bmy}$ satisfies
\begin{equation}\label{corner}
 b_{L_p}(\bmx,\bmy)+b_{R_p}(\bmx,\bmy)
       =s_p\big(e_p(\bmy)-e_p(\bmx)\big).
\end{equation}
In fact, the coefficient of $p$ in the boundary of the $\beta$
part of $\bd E_{\bmx\bmy}$ is $e_p(\bmy)-e_p(\bmx)$. It is also
the alternating sum of the four local multiplicities. The outer
terms vanish, and the inner terms have sign $s_p$.
For a nonzero entry of $\bd$ both inner multiplicities are
nonnegative. Thus a positive crossing cannot be lost and a negative
crossing cannot be gained. In either case the label is unchanged
precisely when both inner multiplicities vanish.

\subsection{The two Alexander filtrations}\label{alex}

Let $X_c$ and $X_d$ be the complexes of the first and second swept
diagrams. Denote the number of coordinates of $\bmx$ in the interior
of $F$ by $r_F(\bmx)$.

\begin{lemma}\label{grad}
In both diagrams $w,z$ are in different regions. With the Alexander
grading defined by the same oriented Seifert surface $S$, we have
\begin{equation}\label{occupancy}
                         A(\bmx)=g-r_F(\bmx).
\end{equation}
If $\eta=1$ on $X_c$ and $\eta=-1$ on $X_d$, then
\begin{equation}\label{signed}
                 A(\bmx)-A(\bmy)=\eta b_z(\bmx,\bmy).
\end{equation}
\end{lemma}
\begin{proof}
Follow the seam from $w$ to $z$ in the direction of increasing $x$.
The domain multiplicity drops by one at an outward passage of its
oriented boundary and increases by one at an inward passage. On the
first diagram we cross precisely the $\beta$ legs. The $\beta$
boundary runs from $\bmx$ to $\bmy$, so its net outward count is
$r_F(\bmx)-r_F(\bmy)$. On the second diagram we cross the $\alpha$ legs.
The $\alpha$ boundary runs from $\bmy$ to $\bmx$. Thus in both cases
$$
              b_z(\bmx,\bmy)=\eta(r_F(\bmy)-r_F(\bmx)).
$$
Every opposite pair meets on $C$, so a generator with $r_F(\bmx)=0$
exists. Using the distinguished crossings and matching the exterior
circles gives a generator with $r_F(\bmy)=2g$. Since $g>0$, the two
basepoints are in different regions.

Drilling only $T_z$ gives the exterior of $K$ with two oppositely
oriented meridional sutures. Indeed, the omitted ball contains the
trivial arc completing $T_z$ to the knot. Its exterior in that ball
adds a boundary collar. The old suture and the meridian of the
drilled arc are the two sutures. We identify the suture pairs in
the two exteriors by a translation of the boundary torus extended
over a collar, matching the orientations of the sutures. This
translation is isotopic to the identity on the underlying exterior.

By Section~\ref{subsec:sweep}, the oriented meridians of the drilled
arcs represent opposite classes. By our convention
$\bd S\cdot m_z=\eta$. Apply Lemma~\ref{special}(iii) with $J=\{z\}$ to the
surface $S_z$ of Section~\ref{subsec:mixed}. Its boundary
misses all the meridians to be filled. The induced surface on
the one-arc exterior still pairs to one with $m_z$. Since
$m_z$ generates the first homology of this exterior, the
induced surface represents $\eta[S]$.

By \cite[Proposition~4.7(2)--(3)]{TY}, the half grading
$\ell_z$ therefore agrees with $\eta A$ up to translation.
Choose the origin of $A$ on the generators by the comparison
with the Seifert grading on $\KHI(S^3,K)$. Equation
\eqref{relative-tangle} gives \eqref{signed}, and the
graded dimensions of $H(X,\bd[\{z\}])$ are those of
$\KHI(S^3,K)$. The support contains $-g$ and $g$ by genus
detection and symmetry
\cite[Proposition~7.16]{KM}, \cite[Remark~3.11]{BS}.
Since $0\le r_F(\bmx)\le 2g$, this determines the additive constant
in $A(\bmx)+r_F(\bmx)$ to be $g$.
\end{proof}

Write $\bd=\bd_0+\bd_1+\cdots$, where $\bd_j$ consists of the
entries with $b_z=j$. Then $\bd_0=\bd[\{z\}]$ and
$\bd_0\bd_1+\bd_1\bd_0=0$. The subcomplexes defining the two
filtrations are
$$
 \calf_j=\langle\bmx\in X_c\mid A(\bmx)\le j\rangle,\qquad
 \calf'_j=\langle\bmx\in X_d\mid A(\bmx)\ge j\rangle,
$$
where the spans are taken over the Heegaard generators.
The first differential is induced by $\bd_1$ on the homology of
$\bd_0$. It lowers $A$ by one on $X_c$ and raises $A$ by one on $X_d$.

\section{Comparison of the first differentials}\label{sec:one}

Lemma~\ref{special} identifies the dimensions of the Alexander
summands. To compare the ranks of the first differentials we
also need the two bypass maps between the same two groups.
As in Lemma~\ref{grad}, put $\eta=1$ on $X_c$ and $\eta=-1$
on $X_d$.

\begin{prop}\label{first}
Let $X$ be either $X_c$ or $X_d$. Then for every $j$,
$$
 \rk\big((\bd_1)_*\colon H(X,\bd_0)_j\longrightarrow
                 H(X,\bd_0)_{j-\eta}\big)
 =
 \begin{cases}
  \rk(d_\downarrow\colon H_j\to H_{j-1})&\text{on }X_c,\\
  \rk(d_\uparrow\colon H_j\to H_{j+1})&\text{on }X_d.
 \end{cases}
$$
\end{prop}

\subsection{The connecting homomorphism}

In the mixed cube of Section~\ref{sec:region} put all variables
except $u_z$ equal to one. Put $u_z=u$ over $R=\bbc[u]/(u^2)$.
For the moment grade by $\ell_z$ and give $u$ degree one.
By Section~\ref{subsec:fillings}, the transferred complex is
$X_R=(X\otimes R,\bd_0+u\bd_1)$. Consider the exact sequence
$$
 0\longrightarrow uX_R\longrightarrow X_R
       \longrightarrow X_R/uX_R\longrightarrow 0.
$$
Multiplication by $u$ identifies the last term with the first,
shifting the grading by one. Under this identification the
connecting homomorphism is induced by $\bd_1$. This comparison holds in each $\ell_z$-grading.
Indeed, the splitting in Section~\ref{subsec:fillings} preserves
$\ell_z$, and in the perturbation formulas a coefficient of
$u^a$ lowers $\ell_z$ by $a$. The transferred maps and homotopies
therefore preserve the total grading. By $R$-linearity they
restrict to the subcomplex multiplied by $u$ and descend to the
quotient modulo $u$. Naturality of the connecting homomorphism
now gives the same ranks on the cube before transfer.

Separate the cube into two faces $C_0,C_1$ according to the value
of the $z$ coordinate. Each increasing path between the faces
crosses in direction $z$ exactly once. Hence the total complex is
the mapping cone of
$$
                  f+uh\colon C_0\otimes R\to C_1\otimes R.
$$
The maps $f$ and $h$ include all terms with a positive and a
negative choice at $z$, respectively, including the higher face
terms. They have degrees zero and $-1$ in $\ell_z$.

\begin{lemma}\label{cone}
In each grading the first differential has the rank of the map
\begin{equation}\label{pencil}
  \ker f_*\longrightarrow\coker f_*,\qquad v\longmapsto[h_*(v)].
\end{equation}
\end{lemma}
\begin{proof}
A cycle $(x,y)$ of the cone modulo $u$ satisfies $dx=0$ and
$fx=\pm dy$. The boundary of the same pair over $R$ is
$(0,\pm uhx)$. The cone exact sequence maps the homology of the
cone onto $\ker f_*$ by projection and embeds $\coker f_*$ into it
by inclusion. The connecting homomorphism is the composition of
this projection, \eqref{pencil} and this inclusion, up to sign.
\end{proof}

Only the coefficient of $u$ is used here. As pointed out in
\cite[Remark~3.10]{BLSY}, the map induced by the negative bypass on
the homology of the positive cone can differ from the full
transferred differential.

\subsection{Representatives at the last vertex}

We recall two facts about the edges. In one direction write
$A_n,A_{n+1}$ for the two integer groups, $p_n^\pm$ for the
bypasses and $F_{n+1}$ for the map to the filled group $B$.
For large $n$, there exist $a,b\in\bbc^\times$ for which
the sequence
\begin{equation}\label{eq:one-filling}
 0\longrightarrow A_n\xrightarrow{\,a p_n^++b p_n^-\,}
 A_{n+1}\xrightarrow{\,F_{n+1}\,}B\longrightarrow0
\end{equation}
is exact by the surgery triangle and
\cite[Lemmas~8.14--8.15]{BLSY}. For a fixed $F_{n+1}$ with
$B\ne0$, the condition $F_{n+1}(a p_n^++b p_n^-)=0$ determines
the ratio $a:b$. We also use \eqref{eq:one-filling} after
filling any of the other directions.

Put $x_i=-\ell_i$. For each $i$ we can choose a cut $k_i$
such that on every parallel $i$-edge the positive map is an
isomorphism from degree $s$ to $s$ for $s<k_i$, and the
negative map is an isomorphism from degree $s$ to $s+1$ for
$s\ge k_i$. Here the degrees refer to $x_i$. These are the
two overlapping ranges of \cite[Lemmas~3.3 and~3.5]{enhanced}.
We verify the uniform choice of the cuts and give a direct
proof of \eqref{eq:one-filling} in Appendix~\ref{app:fillings}.

Let $B_e$ be the group at the vertex of $C_e$ at which all the
coordinates other than $z$ are one. Write $D_{i,e}$ for the incoming
edge in direction $i$ at $B_e$, for $i\ne z$.

\begin{lemma}\label{terminal}
Inclusion induces an isomorphism
$$
         B_e\big/\sum_{i\ne z}\im D_{i,e}\ \longrightarrow\ H(C_e).
$$
On these representatives $f_*$ and $h_*$ are induced by the two
single edges in direction $z$ from $B_0$ to $B_1$.
\end{lemma}
\begin{proof}
Filter $C_e$ by the sum of its varying coordinates. The vertex
differential is zero. We compute the homology of the edge
differential one direction $i\ne z$ at a time. The part
$x_i\ge k_i$ is a subcomplex. Filter the quotient by this
subcomplex first by the other bits and then by $x_i$.
The associated graded consists of the positive $i$-edges
below the cut. These are isomorphisms, so the quotient is acyclic.

In the subcomplex, fix the other bits. The sum of the two
$i$-edges is injective, since the negative edge detects the
highest nonzero component. Subtracting images in descending
order of degree gives a unique representative of each cokernel
class at $x_i=k_i$ in the target. The other edges preserve
$x_i$, so these representatives form a subcomplex whose
inclusion induces an isomorphism on homology, by filtering by
the other bits. Repeating this argument concentrates the edge
homology at $B_e$.

Every element of $B_e$ is a cycle. The vertex one step before it
in direction $i$ has only $D_{i,e}$ as outgoing differential, so
$\im D_{i,e}$ consists of boundaries in the full face complex.
There is only one filtration level left on the next page. It follows
that the displayed map is an isomorphism. The only increasing path
out of $B_0$ in the whole cube is the single edge to $B_1$. This
proves the last assertion.
\end{proof}

\subsection{The same identifications for the two bypass maps}

\begin{lemma}\label{same}
There are identifications of $H(C_0)$ and $H(C_1)$ with the sutured
instanton groups of two consecutive integral slopes on the exterior
of $K$, preserving the relative surface grading, under which $f_*$
and $h_*$ are the two bypass maps up to nonzero scalars.
\end{lemma}
\begin{proof}
By Lemma~\ref{terminal}, $f_*$ and $h_*$ are induced by the
two $z$-edges from $B_0$ to $B_1$. We identify the two
quotients by filling all meridians except $m_z$ in the same
order. Commuting these fillings past either bypass gives
a single scalar for that sign, independent of the grading.

\smallskip
\noindent\emph{The targets of the bypasses.}
For either sign the bypass increases the twist by one.
We identify the two outputs by straightening the sutures
in the same annulus relative to its ends. In
\cite[(6.13) and Theorem~7.2(3)]{BLSY} the negative bypass
is followed by excision to the positive closure. As we check in
Appendix~\ref{subsec:cancel}, this excision represents the
canonical change of marked closure by
\cite[Proposition~6.10]{LiK}. The ambiguity is a single scalar
on the whole group \cite[Theorem~9.10]{BSnat}. Thus the two
maps have the same target, and the identification on the
sutured manifold is supported away from the other meridians.

\smallskip
\noindent\emph{Filling maps.}
Write $A_v$ for the group at a vertex $v$ of the whole cube.
Use the signed edge representatives $p_{i,v}^\pm\colon A_v\to
A_{v+i}$ of the mixed cube, where $v+i$ changes coordinate $i$
from zero to one. Write $F_i(v)$ for the map filling $m_i$ at $v$.
It is the contact two-handle map of
\cite[Remark~3.7 and the paragraph preceding Lemma~3.9]{enhanced}.
For $i\ne j$ we have
\begin{equation}\label{squares}
 F_i(v+j)p_{j,v}^\pm
          \doteq \bar p_{j,v}^\pm F_i(v),
\end{equation}
where the bar denotes the bypass after filling and $\doteq$ denotes
equality up to a nonzero scalar. Indeed the filling handle is
disjoint from the contact one-handle of either bypass. After this
one-handle is attached, the bypass two-handle lies in the same
local region together with the new handle. It is still disjoint
from the filling handle. Apply \cite[Lemma~3.14 and
Theorem~6.2(1)]{Li} twice. The local identifications of the outputs
are unchanged by the filling. In particular the filling maps
in \eqref{squares} work for both signs. Distinct fillings likewise
commute up to units.

At the two ends of an edge in direction $i$ we have
$$
             F_i(v+i)p_{i,v}^\pm\doteq F_i(v)
$$
by \cite[Remark~3.7]{enhanced}. Apply \eqref{eq:one-filling}
at $n_i-1$ and $n_i$.
Both filling maps are onto, and
\begin{equation}\label{eq:fill-difference}
          \dim A_{v+i}-\dim A_v=\dim A_{\rm filled}.
\end{equation}
Here $A_{\rm filled}$ denotes the common group after filling $i$.
These assertions hold at every intermediate stage.

\smallskip
\noindent\emph{The coefficients.}
Temporarily fill all the meridians, including $m_z$. The composition
at $v$ is a surjection
$$
          t_v\colon A_v\longrightarrow\SHI(M)\cong\bbc,
$$
since $M$ is the sutured ball \cite[Remark after Definition~7.10]{KM}. Fix one
representative at every vertex. Filling $i$ first gives nonzero
scalars $c_{i,v}^\pm$ defined by the exact equalities
$$
              t_{v+i}p_{i,v}^\pm=c_{i,v}^\pm t_v .
$$
For $i\ne j$ and either sign $\epsilon$, the signed cube square gives
$$
 p_{j,v+i}^+ p_{i,v}^\epsilon+
 p_{i,v+j}^\epsilon p_{j,v}^+=0 .
$$
These are the constant and $u_i$ coefficients of the square of the
mixed differential on that face. The vertex differentials vanish.
Postcomposing with $t_{v+i+j}$ and using $t_v\ne0$, we obtain
$$
 c_{j,v+i}^+ c_{i,v}^\epsilon+
 c_{i,v+j}^\epsilon c_{j,v}^+=0 .
$$
Dividing the two identities shows that
$\rho_i=-c_{i,v}^+/c_{i,v}^-$ is independent of $v$.
For the normalized edges of Appendix~\ref{subsec:surgeries} we
have $\rho_i=-1$, since the incidence sign is common to
both choices. The argument above also works for any representatives
satisfying the signed square relations. Moreover,
$$
 F_i(v+i)(p_{i,v}^++\rho_i p_{i,v}^-)=0 .
$$
Indeed both terms before rescaling are scalar multiples of $F_i(v)$.
Their ratio is unchanged by composing with the remaining fillings,
since the resulting map $t_v$ is nonzero.

\smallskip
\noindent\emph{The two identifications.}
On the whole cube let $\Lambda$ multiply a homogeneous vector by
$\prod_{i\ne z}\rho_i^{-\ell_i}$, using the integral half gradings
of Section~\ref{subsec:mixed}. Conjugating by $\Lambda$ changes
$p_{i,v}^++p_{i,v}^-$ to $p_{i,v}^++\rho_i p_{i,v}^-$ for $i\ne z$
and leaves both $z$ edges unchanged. Indeed, a negative
$i$-edge lowers $\ell_i$ by one and every edge in a different
direction preserves $\ell_i$.

Let $\Phi_e\colon B_e\to G_e$ fill all meridians except $m_z$
in one fixed order on both faces. Since each incoming direction
can be filled first, $\Phi_e\Lambda|_{B_e}$ kills every incoming
image $\im D_{i,e}$. By Lemma~\ref{terminal} it induces a surjection
$$
          U_e\colon H(C_e)\longrightarrow G_e,\qquad
          U_e([x])=\Phi_e\Lambda x .
$$
To see that it is an isomorphism, take the Euler characteristic of
the edge complex in the proof of Lemma~\ref{terminal}, graded by
the number $k(v)$ of zero coordinates other than $z$.
Its homology is concentrated in degree zero. Hence
$$
          \dim H(C_e)=\sum_{v_z=e}(-1)^{k(v)}\dim A_v
                        =\dim G_e ,
$$
where the last equality follows by applying
\eqref{eq:fill-difference} in each direction other than $z$.
In particular
$$
             \ker\Phi_e=\Lambda\left(\sum_{i\ne z}\im D_{i,e}\right).
$$
This describes the quotient for both signs at once.

Let $v$ be the vertex of $B_0$. All transverse coordinates
of $v$ are one, so no higher face term occurs on $B_0$.
For $x\in B_0$ and either sign, \eqref{squares} gives
$$
 \Phi_1\Lambda p_{z,v}^\pm x
     =\Phi_1p_{z,v}^\pm\Lambda x
     =s_\pm\,\psi_{z,\pm}^{\rm filled}\Phi_0\Lambda x
$$
for some $s_\pm\in\bbc^\times$. The scalars are products of
the units in the successive filling squares on the whole
groups, hence are independent of the grading of $x$. By
Lemma~\ref{terminal} we obtain
$$
 U_1 f_*=s_+\psi_{z,+}^{\rm filled}U_0,\qquad
 U_1 h_*=s_-\psi_{z,-}^{\rm filled}U_0 .
$$
In $G_0$ and $G_1$ the two suture systems have consecutive integral
slopes, since they differ by one meridional twist, as described below.

\smallskip
\noindent\emph{The gradings.}
At either final slope choose a Seifert surface transverse to the
cocores of the fillings, with boundary away from their endpoints.
Stabilize it away from the feet if necessary to make it admissible.
Working backwards, puncture the surface at each cocore. Each new
boundary circle misses the attaching curve and meets the sutures
twice, so $\tfrac12|\bd S\cap\gamma|-\chi(S)$ increases by two.
The filling maps preserve the resulting gradings
\cite[Lemma~3.9]{enhanced}. The punctured surface has boundary
intersection $\eta$ with $m_z$ and zero with the other meridians.
Since the meridians form a basis and the arc exterior has connected
boundary, \cite[Proposition~4.7(2)--(3)]{TY} identifies its relative
grading with $\eta\ell_z$ in Alexander units. The diagonal map
$\Lambda$ preserves this grading, as required.
\end{proof}

\subsection{The meridional bypass triangle}

\begin{proof}[Proof of Proposition~\ref{first}]
We use the convention of \cite[Section~2.2]{LY2}, choosing the
ambient manifold there so that its negatively oriented exterior
is the exterior in use. Write $\lambda,\mu$ for the Seifert
longitude and meridian in that convention, $\Gamma_n$ for the
group with two sutures of classes $\pm(\lambda-n\mu)$, and
$\Gamma_\mu$ for the meridional group.

After the other fillings only the two band sums at $T_z$ remain.
They give a pair of parallel longitudes for some framing. The
twists in direction $z$ give consecutive integral slopes
\cite[Figures~3--6 and Remark~3.1]{BLSY}. Changing the initial
framing translates the integer $n$. In the second diagram the
orientation of the knot is reversed, so $(\lambda,\mu)$ changes
to $(-\lambda,-\mu)$. The unoriented slope and the direction
of the twist are unchanged. With the orientation just specified,
our pair is the one in \cite[(8.12) and Remarks~8.11--8.12]{BLSY}.
Use a boundary isotopy to put the two sutures and the
transverse meridian in standard position. The two arcs in
\cite[Figure~4]{BLSY} are the pair associated to this meridian
in \cite[Section~4]{LY1}. Only the unordered pair of arcs is relevant at this stage.

Here one must distinguish an isotopy matching the oriented sutures
from the conjugation isomorphism for reversed sutures. We use a
single isotopy at each slope and transport both arcs with it.
If the suture convention is reversed, use the compatible choices
of \cite[Lemma~3.34]{LYlarge}. The isomorphism $\iota_\gamma$
of \cite[(3.6)]{LYlarge} reverses the grading and exchanges the
two signs simultaneously. In particular, the rank of the lowering
map from $-j$ to $-j-1$ equals the rank of the raising map from
$j$ to $j+1$ by \cite[Corollary~3.35]{LYlarge}. This gives the
same convention when we express both comparisons in the grading
of the fixed surface $S$. We need no canonical identification
independent of the boundary isotopy.

By Lemma~\ref{same} choose $\sigma\in\{+1,-1\}$ so that
$f_*\doteq\psi^n_{\sigma,n+1}$ and
$h_*\doteq\psi^n_{-\sigma,n+1}$. In the Seifert framing the
parameters of \cite[Section~2.2]{LY2} are $p=1$ and $q=0$.
In their grading convention the triangle of
\cite[Lemma~2.4]{LY2} in grading $j$ is
$$
  \Gamma_n\big(j+\tfrac{\sigma(n+1)}2\big)
  \xrightarrow{f_*}\Gamma_{n+1}\big(j+\tfrac{\sigma n}2\big)
      \xrightarrow{b}\Gamma_\mu(j)
      \xrightarrow{a}\Gamma_n\big(j+\tfrac{\sigma(n+1)}2\big).
$$
Here $a=\psi^\mu_{\sigma,n}$ and $b=\psi^{n+1}_{\sigma,\mu}$.
Index both slope groups by the displayed $j$. Then $f_*,a,b$
have degree zero and $h_*$ has degree $\sigma$, by the other
triangle. Reversing the Seifert class negates all grading shifts.
Since $\im a=\ker f_*$ and $\ker b=\im f_*$, the map in
\eqref{pencil} has the rank of $b h_* a$ in each grading. By
\cite[Lemma~2.7 and (6.2)]{LY2},
$$
 b h_* a\doteq
 \psi^{n+1}_{\sigma,\mu}\psi^n_{-\sigma,n+1}\psi^\mu_{\sigma,n}
 \doteq\psi^n_{\sigma,\mu}\psi^\mu_{\sigma,n}=d_{1,\sigma}.
$$

It remains to match the grading origins. Use the fixed class $[S]$
on both sides of the comparison. In the cone $f_*$ has degree zero
and $h_*$ has degree $-\eta$ in $\eta\ell_z$. We first check that both
$f_*$ and $h_*$ are nonzero for large $n$.
In the one-arc surgery triangle, filling gives the sutured ball.
Its group has dimension one \cite[Remark after Definition~7.10]{KM}. By
\eqref{eq:one-filling}, $\dim\Gamma_{n+1}=\dim\Gamma_n+1$ for all sufficiently
large $n$. For either sign the bypass triangle gives
$$
 2\rk f_*=2\rk h_*=
       \dim\Gamma_n+\dim\Gamma_{n+1}-\dim\Gamma_\mu>0
$$
once $n$ is large enough. Thus the degree of $f_*$ fixes the
difference of the two grading origins. Since $h_*$ is also
nonzero, we can compare its degree with that of $f_*$ even
when $b h_* a$ vanishes. The difference is $\sigma$ in the
displayed triangle and $-\eta$ in the grading defined by $[S]$.
Thus $\sigma=-\eta$ if the Seifert classes agree. If they are
opposite, both shifts in the triangle change sign when expressed
using $[S]$.

Only a common translation remains. In either indexing, if
$f_j$ denotes the restriction in
grading $j$, the dimension of the third term is
$\dim\ker f_j+\dim\coker f_j$. In the cone and on $\Gamma_\mu$
the support of this term is centered at zero. Thus the common
translation is zero. The two bypass differentials are independent
of the slope up to units \cite[(6.2)]{LY2}. The shift $-\eta$
selects $d_\downarrow$ in the first diagram and $d_\uparrow$ in
the second. Lemma~\ref{cone} finishes the proof.
\end{proof}

\section{Comparing the two ranks}\label{disk}

In knot Floer homology we use continuation maps to compare the pairs of subcomplexes before
and after a sweep in \cite[Lemma~5.1]{W} . To compare the ranks on our swept diagrams
with those on the common diagram of Section~\ref{subsec:crossings},
we use the surface gradings to determine the three homology
dimensions in each short exact sequence.

\subsection{An inclusion and a projection}

In the first swept diagram let $V$ and $W$ be spanned by the
generators containing $c_1,\ldots,c_r$ and $c_2,\ldots,c_r$,
respectively. By \eqref{corner} both are subcomplexes. In the
second diagram a differential cannot introduce a $d_i$. Hence
the generators missing at least one of $d_2,\ldots,d_r$ span a
subcomplex. Let $W'$ be the quotient by this subcomplex and let
$V'$ be the further quotient in which we require $d_1$.

Let $a,a'$ be the ranks on homology of
$$
                  V\incl W,\qquad W'\onto V',
$$
respectively. In the common diagram use the same conditions on
the $c_i$ and $d_i$ and write the corresponding maps as
$$
             I\colon V_c\incl W_c,\qquad L\colon W_d\onto V_d .
$$
We use one differential on the common diagram. We will prove
$a=\rk I_*$ and $a'=\rk L_*$.

\subsection{The labels at the distinguished crossings}

Fix a set $E$ of the $c_i$ for the first sweep or of the $d_i$
for the second. Label a generator $\bmx$ by the vector
$e(\bmx)=(e_p(\bmx))_{p\in E}$. In each diagram retain just the
entries of $\bd$ preserving this vector.

\begin{lemma}\label{labels}
The resulting matrix is a differential. For every
$\nu\in\{0,1\}^E$, the homology of the summand labeled by $\nu$
has the same dimension before and after the sweep.
\end{lemma}
\begin{proof}
\emph{The region points.}
In the common diagram mark one point in each of the two inner
sectors at each specified crossing. At $c_i$ the sectors lie in
the bigons between $v_i,c_i$ and $c_i,d_i$. At $d_i$ they lie in
the bigons between $c_i,d_i$ and $d_i,e_i$. This is the reason for
adding $u_i,v_i$ in Figure~\ref{fig:five}. Within either family the
chosen bigons are distinct. We use just one region point in $B_i$
for both comparisons.

For the comparison at $c_i$, place the point of $B_i$ near $c_i$,
and for the comparison at $d_i$ place it near $d_i$. More precisely,
in identifying the common diagram with either diagram before its
sweep we may compose with an isotopy supported inside $B_i$ taking
the fixed point to the desired position. This changes neither the
attaching graph nor its region indices. Thus the points for the
family under consideration are near crossings on $F$, outside the
collar of the sweep.

We check that these points lie in distinct regions after the sweep.
For each chosen bigon, add to its two-chain the trace of its moving
edge during the isotopy, with sign chosen to replace that edge by
its final position. The endpoints of the edge are fixed. The
boundary of the resulting two-chain lies on the final attaching
graph. Its local multiplicity is constant on each complementary
region. It is one at the chosen point of this bigon and zero at
$w$ and at all the other chosen points, since the isotopy misses
these points. This proves the assertion, including separation from
$w$. If $z$ is in one of these regions we use that same region
index when specifying the $z$ variable.

Let $J$ index the marked regions. By \eqref{corner} and
nonnegativity, the differential preserving the labels is exactly
$\bd[J]$. This proves the first assertion.

\smallskip
\noindent\emph{The relative gradings.}
After removing small disks at $w$ and the points of $J$, the sweep
is an isotopy of one attaching system supported off the boundary.
It gives a diffeomorphism of the two sutured manifolds $M(J)$
preserving each oriented meridian. Indeed, let $h_t$ be an ambient
isotopy of the punctured surface realizing the sweep of the moving
system. On the Heegaard product use
$$
         (q,\tau)\longmapsto (h_{\chi(\tau)}(q),\tau),
$$
where $\chi$ is one near the moving end and zero near the stationary
end. This map extends over the attaching handles and is the
identity near the vertical boundary.

For $i\in J$ the surfaces used to define $\ell_i$ on the two sides
induce the same relative class under this diffeomorphism. Indeed,
both are dual to $m_i$ in the meridian basis. The boundary of $M(J)$
is connected, so $M(J)$ is strongly balanced. By
\cite[Proposition~4.7(3)]{TY} the two surface gradings differ by a
constant for each $i$. Hence by Lemma~\ref{special} the simultaneous
graded dimensions of $H(X,\bd[J])$ on the two sides agree up to a
single translation of the vector $(\ell_i)_{i\in J}$.

By \eqref{relative-tangle} and \eqref{corner} there are constants
$C_p$, one for each specified crossing in each diagram, such that
$$
       e_p(\bmx)=C_p-s_p\big(\ell_{L_p}(\bmx)+\ell_{R_p}(\bmx)\big).
$$
The signs $s_p$ are unchanged by the sweep. Summing the simultaneous
graded dimensions with a given label therefore gives
\begin{equation}\label{translate}
                 h_{\rm after}(\nu+v)=h_{\rm before}(\nu)
\end{equation}
for a fixed vector $v$. Here $h$ denotes the homology dimension
at a label, extended by zero outside $\{0,1\}^E$.

\smallskip
\noindent\emph{Determining the translation.}
Introduce a variable $t_p$ for each $p\in E$. Give a crossing $q$
weight $\omega(q)=t_q$ if $q\in E$ and weight $1$ otherwise.
Over $\mathbb F_2$ consider the matrix
$$
        G_{ij}(\mathbf t)=\sum_{q\in\beta_i\cap\alpha_j}\omega(q).
$$
Its determinant counts generators according to their labels.
In each label the dimension of homology differs from that of the
chain group by twice the rank of its differential. Thus, reducing
the dimensions modulo two, we have
$$
       \det G(\mathbf t)
        =\sum_{\bmx}\mathbf t^{e(\bmx)}
        =\sum_{\nu}h(\nu)\mathbf t^\nu .
$$
Each entry of $G$ is unchanged by the sweep. The specified crossings
are fixed, and the total number of intersections of each pair of
circles is unchanged modulo two. Moreover, $G(\mathbf 1)$ is the
modulo two intersection matrix of a Heegaard diagram of $S^3$,
so $\det G(\mathbf 1)=1$.

In particular, some label $\nu$ has odd homology dimension on
\emph{both} sides. By \eqref{translate} the two labels $\nu+v$
and $\nu-v$ must both belong to $\{0,1\}^E$. Since each coordinate
of $\nu$ is zero or one, this forces $v=0$.
\end{proof}

\subsection{The ranks on homology}

For a finite dimensional complex $U$ write $h(U)=\dim H(U)$.

\begin{prop}\label{ranks}
We have $h(V)=h(V_c)$, $h(V')=h(V_d)$ and
$$
                      a=\rk I_*,\qquad a'=\rk L_* .
$$
\end{prop}
\begin{proof}
Require occupancy at the crossings numbered $2,\ldots,r$.
The corresponding diagonal block of the differential is the matrix
of the restriction to $W$ in the first diagram and of the quotient
$W'$ in the second. By Lemma~\ref{labels},
$$
                    h(W)=h(W_c),\qquad h(W')=h(W_d).
$$
Including the first crossing and requiring it to be occupied gives
the two equalities concerning $V,V'$. Requiring it to be unoccupied
instead gives
$$
         h(W/V)=h(W_c/V_c),\qquad
         h(\ker(W'\onto V'))=h(\ker L).
$$
Let $0\to U\xrightarrow{i}Y\xrightarrow{p}Z\to0$ be a short exact
sequence of complexes and let $\delta$ be the connecting homomorphism.
Since $h(U)=\rk i_*+\rk\delta$, $h(Y)=\rk i_*+\rk p_*$ and
$h(Z)=\rk p_*+\rk\delta$, we have
$$
 2\rk i_*=h(U)+h(Y)-h(Z),\qquad
 2\rk p_*=h(Y)+h(Z)-h(U).
$$
Applying the first identity to the two inclusions and the second
to the two projections proves the proposition.
\end{proof}

\section{Proof of Theorem~\ref{strong}}\label{sec:proof}

We first identify the homology of $V$ and $V'$ with the
bottom term. We then bound the ranks of $P$ and $Q$ using
the two adjacent Alexander gradings. On the common diagram
we then use the elementary bigons to embed $\im L_*$ in
$\ker I_*$.

\subsection{Removing the extra states in the bottom grading}

Write
$$
             U=\calf_{-g},\qquad U'=X_d/\calf'_{1-g}.
$$
By Lemma~\ref{grad}, a generator represents a basis element of
either bottom complex precisely when all $r$ page circles of
each system are matched on $F$. In particular $V$ is a subcomplex
of $U$, and the projection to $V'$ factors through $U'$.

\begin{lemma}\label{bottom}
The inclusion $V\incl U$ and the projection $U'\onto V'$ induce
isomorphisms on homology.
\end{lemma}
\begin{proof}
We use the same three rectangles as in
\cite[proof of Proposition~4.3]{W} to pair the states in
each block. We impose the two distinguished crossings of one
block at a time. Let $U_j\subset U$ be spanned by the
generators containing
$c_1,\ldots,c_{2j}$. Let $U'_j$ be the quotient of $U'$ by the
span of the generators missing at least one of $d_1,\ldots,d_{2j}$.
By \eqref{corner} we have maps of complexes
$$
\begin{aligned}
 U=U_0&\supset U_1\supset\cdots\supset U_g=V,\\
 U'=U'_0&\onto U'_1\onto\cdots\onto U'_g=V'.
\end{aligned}
$$
Fix $1\le j\le g$. We shall show that both
$$
           U_{j-1}/U_j,\qquad \ker(U'_{j-1}\onto U'_j)
$$
are acyclic. In either case the first $j-1$ blocks are fixed
and the distinguished pair in block $j$ is excluded.

\smallskip
\noindent\emph{The choices in block $j$.}
A moving leg meets only earlier stationary legs in the collar
of $F$. Thus the two moving circles of the first block must use
the two stationary circles of that block. Removing these four
circles and repeating the argument shows that the matching on
$F$ respects every block.

Number the legs in block $j$ locally from $1$ to $4$ and write
$ab$ for the crossing of stationary leg $a$ with moving leg $b$,
where $a<b$. Write $p_1,p_2$ for the distinguished crossings.
The two arcs have ends $1,3$ and $2,4$, respectively. If each
moving circle is matched to its own stationary circle, the choices
are one of $p_1,13$ and one of $p_2,24$. If the matching is
exchanged, one coordinate must be $23$ and the other is one of
$12,14,34$. Deleting $(p_1,p_2)$ leaves six states.

The three rectangles in Figure~\ref{fig:pairs} pair the six
states. In positive cyclic order their corners are
$$
\begin{aligned}
 E_1&\colon (12,p_2,23,13),\\
 E_2&\colon (23,p_1,34,24),\\
 E_3&\colon (13,23,24,14).
\end{aligned}
$$

\begin{figure}[!ht]
\centering
\includegraphics[page=4,width=.94\linewidth]{figures/hexagon/instanton-diagrams.pdf}
\caption{The rectangles of one block, drawn separately.
The arrows follow the moving sides in the positive boundary
orientation. The filled corners form the source in the first
diagram and the target in the second.}
\label{fig:pairs}
\end{figure}

From $p_2$ towards the second endpoint we first meet $12$ on
the moving leg and $23$ on the stationary leg. Stationary leg
$1$ through $12$ and moving leg $3$ through $23$ meet at $13$,
completing $E_1$. Similarly, from $p_1$ towards the third
endpoint we meet $23$ and $34$, with $24$ completing $E_2$.
The rectangle $E_3$ lies between stationary legs $1,2$ and
moving legs $3,4$. By Section~\ref{subsec:sweep} the crossings
on each side are consecutive. The strips leading to the collar
are empty, so all three rectangles are elementary and miss $w$.

Opposite corners give the two states paired by each rectangle.
For example, $E_1$ pairs $(12,23)$ with $(p_2,13)$. With the
orientation $dx\wedge ds$ the positive boundary runs away from
the seam along the moving leg of smaller index. Thus in each
list the first and third corners are the source in the first
diagram, where the moving legs are $\beta$ legs. In the second
diagram the moving legs are $\alpha$ legs and the roles of
source and target are reversed.

\smallskip
\noindent\emph{Isolating the three pairs.}
Filter each of the two complexes by the sublevel sets of
$$
         \sum_{R\in\mathcal R\setminus\{E_1,E_2,E_3\}}\ell_R .
$$
Here we omit only the three regions of block $j$. By
\eqref{relative-tangle} and Lemma~\ref{special}(i), the sum
cannot increase along the differential. Equality holds exactly
when the domain is supported on these three rectangles. Hence
on the associated graded all coordinates outside block $j$
are fixed.

To distinguish the three pairs, assign the following values to
the crossings in the block.
$$
\begin{array}{c|cccc}
 q & p_1,p_2,23 & 12,13 & 24,34 & 14\\ \hline
 \lambda(q)&0&1&2&3 .
\end{array}
$$
On each rectangle the sums at opposite corners agree. Thus the
boundary of its $\beta$ sides pairs to zero with $\lambda$,
and the same holds for any integral combination of the three
rectangles. Since the $\beta$ boundary runs from the source to
the target, the sum of $\lambda$ over the two coordinates is
preserved. This sum is $i$ on both states paired by $E_i$.

For fixed coordinates elsewhere, each pair therefore gives a
two-dimensional summand. Its two states lie at the same
filtration level, since the rectangle itself joins them.
Its sides belong to distinct circles of each system, so
Lemma~\ref{small} gives a nonzero differential on this summand
in either diagram. Such a summand is acyclic. The filtrations
are finite, so the quotient and kernel above are acyclic as
well. Composing the isomorphisms for $j=1,\ldots,g$ proves the
lemma.
\end{proof}

\subsection{The two estimates}

Put $t=\dim T$. By Lemmas~\ref{special}, \ref{grad} and~\ref{bottom},
$h(V)=h(V')=t$.

\begin{prop}\label{estimates}
We have
\begin{equation}\label{two-bounds}
                  \rk Q\ge t-a,\qquad \rk P\ge t-a'.
\end{equation}
\end{prop}
\begin{proof}
In the first diagram $V\subseteq U$ and $W\subseteq\calf_{1-g}$.
Consider the exact sequence
$$
 0\longrightarrow U\longrightarrow\calf_{1-g}
       \longrightarrow\calf_{1-g}/U\longrightarrow0 .
$$
The connecting homomorphism is induced by $\bd_1$ from $1-g$ to
$-g$, since the sequence involves only two consecutive gradings.
If $[x]\in H(V)$ dies in $H(W)$, write $x=\bd y$ with $y\in W$.
Then $y$ modulo $U$ is a cycle and its image under the connecting
homomorphism is $[x]$ in $H(U)$. This accounts for a subspace of
dimension $t-a$ in the image, by Lemma~\ref{bottom}. Proposition~\ref{first}
gives the bound on $\rk Q$.

In the second diagram put $Y'=X_d/\calf'_{2-g}$. We have the
commutative diagram
$$
\begin{array}{ccccccccc}
 0&\to&\calf'_{1-g}/\calf'_{2-g}&\longrightarrow&Y'
   &\longrightarrow&U'&\to&0\\
 &&&&\downarrow&&\downarrow\\
 &&&&W'&\longrightarrow&V'.
\end{array}
$$
Indeed a generator containing $d_2,\ldots,d_r$ has grading at most
$1-g$, so the projection onto $W'$ factors through $Y'$. The top
row is exact. Its connecting homomorphism is induced by $\bd_1$
from $-g$ to $1-g$. Every class in its kernel lifts to $H(Y')$,
so its image in $H(V')$ lies in the image of $H(W')\to H(V')$.
The right vertical map induces an isomorphism by Lemma~\ref{bottom}.
Hence this kernel has dimension at most $a'$. By
Proposition~\ref{first}, $t-\rk P\le a'$.
\end{proof}

\subsection{Changing one distinguished crossing at a time}

In the proof of the corresponding factorization for knot Floer
homology, We weight holomorphic
disks by their multiplicities in the bigons $B_i$ in \cite[Proposition~6.1]{W} .
Here the surface grading of each $B_i$ singles
out a map from a quotient to a subcomplex. We prove that each
map is invertible and use the grading of $B_1$ to construct
the homotopy.

\begin{prop}\label{factor}
There is a chain isomorphism $D\colon V_d\to V_c$ such that $IDL$
is chain nullhomotopic.
\end{prop}
\begin{proof}
Fix $i$. At any of the other indices we may require $c_j$ by
taking a subcomplex or require $d_j$ by taking a quotient, as
in Section~\ref{disk}. Write $Y$ for the resulting complex,
leaving index $i$ unrestricted. These conditions can be imposed
in any order. Indeed, by \eqref{corner} a differential can
neither remove $c_j$ nor introduce $d_j$, and the resulting
matrix is the restriction to rows and columns satisfying all
the conditions. At index $i$ write
$$
                Y(d_i)\xleftarrow{\ q_i\ }Y
                    \xleftarrow{\ j_i\ }Y(c_i)
$$
for the quotient requiring $d_i$ and the inclusion requiring
$c_i$, respectively.

\smallskip
\noindent\emph{The map for one bigon.}
By \eqref{relative-tangle} the drop in $\ell_{B_i}$ along a
nonzero entry of the differential is its multiplicity in $B_i$.
Since $B_i$ is an inner sector at both $d_i$ and $c_i$,
\eqref{corner} gives
$$
 0\le b_{B_i}(\bmx,\bmy)
 \le \min\{e_{d_i}(\bmx)-e_{d_i}(\bmy),
           e_{c_i}(\bmy)-e_{c_i}(\bmx)\}\le 1 .
$$
Write $\bd=\delta_0+\delta_1$ on $Y$ according to this drop.
The component $\delta_1$ requires $d_i$ in the source and
$c_i$ in the target. Hence it has a unique factorization
$$
       \delta_1=j_i\Phi_i q_i,\qquad
       \Phi_i\colon Y(d_i)\longrightarrow Y(c_i).
$$
The parts of $\bd^2=0$ of drops one and two give
$\delta_0\delta_1+\delta_1\delta_0=0$ and $\delta_1^2=0$.
Thus $\bd\delta_1+\delta_1\bd=0$. Since $q_i$ is onto and
$j_i$ is injective, $\Phi_i$ anticommutes with the induced
differentials.

Pair a generator $\bmx$ of $Y(d_i)$ with the generator
$\bmx^+$ of $Y(c_i)$ obtained by changing just $d_i$ to $c_i$.
This is a bijection since the two crossings lie on the same
pair of circles. Order both bases by the sum of the $\ell_R$
over $R\in\mathcal R\setminus\{B_i\}$. Paired generators have the same sum, as
$E_{\bmx\bmx^+}=B_i$. Every entry of $\Phi_i$ weakly decreases
the sum, and equality forces the domain to be supported in
$B_i$ alone. Its multiplicity there is one, so the target
must be $\bmx^+$. By Lemma~\ref{small} the corresponding
coefficient is nonzero. Thus the matrix of $\Phi_i$ is triangular with nonzero diagonal.

\smallskip
\noindent\emph{Keeping the first crossing free.}
For $1\le i\le r$ let $Y_i$ be the complex obtained by requiring
$$
                c_2,\ldots,c_i,\qquad d_{i+1},\ldots,d_r .
$$
Changing $d_i$ to $c_i$ while keeping the other requirements
fixed gives $\Phi_i\colon Y_{i-1}\to Y_i$ for $2\le i\le r$.
In particular
$$
        G=\Phi_r\cdots\Phi_2\colon W_d=Y_1\longrightarrow Y_r=W_c
$$
is invertible and anticommutes with $\bd$ since $r-1$ is odd.
By \eqref{corner}, each $\Phi_i$ takes the span of generators
missing $d_1$ into the corresponding span in its target.
The two spans have the same dimension by the pairing
$\bmx\leftrightarrow\bmx^+$, so the restriction is an
isomorphism. Passing to the quotients requiring $d_1$ gives
the commutative square
$$
\begin{array}{ccc}
 W_d&\xrightarrow{\ G\ }&W_c\\
 {\scriptstyle L}\downarrow&&\downarrow{\scriptstyle q_1}\\
 V_d&\xrightarrow{\ \overline G\ }&W_c(d_1).
\end{array}
$$

Finally take $Y=W_c$ and $i=1$. Then $Y(c_1)=V_c$ and $j_1=I$.
Both $\overline G$ and $\Phi_1$ are invertible and anticommute
with the differentials. Consequently
$D=\Phi_1\overline G\colon V_d\to V_c$ is a chain isomorphism.
By the square,
$$
              IDL=I\Phi_1q_1G=\delta_1 G ,
$$
where $\delta_1$ now denotes the part of the differential of
$W_c$ lowering $\ell_{B_1}$ by one.

Choose an origin for $\ell_{B_1}$ and let $\Lambda$ multiply
each generator of $W_c$ by its $\ell_{B_1}$ grading. On an
entry from $\bmx$ to $\bmy$, the commutator
$\bd\Lambda-\Lambda\bd$ multiplies the entry by the drop in
grading. This drop is zero or one. Since $\bd G=-G\bd$, it follows that
$$
       IDL=(\bd\Lambda-\Lambda\bd)G
           =\bd(\Lambda G)+(\Lambda G)\bd .
$$
The homotopy $\Lambda G$ takes values in $W_c$ because
$\Lambda$ acts on $W_c$ itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{strong}]
By Proposition~\ref{factor}, $D_*$ embeds $\im L_*$ into $\ker I_*$.
Proposition~\ref{ranks} and Lemma~\ref{bottom} give
$$
                 a'=\rk L_*\le h(V_c)-\rk I_*=t-a.
$$
Combining this with \eqref{two-bounds}, we obtain
$$
             \rk P+\rk Q\ge 2t-a-a'\ge t=\dim T .
$$
For the upper bound, the commutation relation
\cite[Theorem~6.5]{LY2} and $H_{-g-1}=0$ imply $QP=0$.
Thus $\im P\subseteq\ker Q$, and
$\rk P+\rk Q\le\dim\ker Q+\rk Q=\dim N$.
\end{proof}

\begin{proof}[Alternative proof of Theorem \ref{thm:main}]
By \cite[Theorem~1.3]{Jia}, the two ends of the Alexander-graded
spectral sequence \cite[Theorem~1.6]{BLSY} have equal total
dimension. Hence it collapses. Cancelling the common factor
$(1+t^{-1})^n$ in the graded dimension polynomials gives
$\dim H_j=\dim\HFK(S^3,K,j;\bbc)$ for every $j$. Now apply
the rank inequality \cite[Corollary~1.2]{W}.
\end{proof}

\section{Applications}\label{sec:app}

We use Theorem~\ref{strong} first for each of the two
differentials on $\KHI(S^3,K)$ and then for linear
combinations of them.

\subsection{The ranks of the first differentials}

\begin{proof}[Proof of Corollary~\ref{nonzero}]
By \cite[(3.6), Lemma~3.34 and Corollary~3.35]{LYlarge},
conjugation reverses the Alexander grading and interchanges the
two first differentials. In particular,
\begin{equation}\label{reflected}
 \rk(d_\uparrow|_{H_j})=\rk(d_\downarrow|_{H_{-j}})
\end{equation}
for every $j$. Summing gives equality of the two total ranks.
The restrictions of $d_\uparrow$ to $H_{-g}$ and $H_{g-1}$ have
ranks $\rk P$ and $\rk Q$, respectively. Since $g\ge1$, their
images lie in distinct gradings. Thus
$$
       \rk d_\uparrow\ge\rk P+\rk Q\ge\dim T
                      =\dim\KHI(S^3,K,g)
$$
by Theorem~\ref{strong} and symmetry.
\end{proof}

\subsection{Unreduced singular instanton homology}

Write $I^\sharp(R)=I^\sharp(S^3,K;R)$ and
$I^\natural(R)=I^\natural(S^3,K;R)$ for the unreduced and reduced
singular instanton homologies, respectively. Take total dimensions
over all homological gradings.

\begin{proof}[Proof of Corollary~\ref{torsion}]
We first bound the rank of a linear combination of the two first
differentials for any knot of positive genus in an oriented
three-sphere. Let $H=\bigoplus_j H_j$.
For any $c_\uparrow,c_\downarrow\in\bbc^\times$ put
$$
       B=c_\uparrow d_\uparrow+c_\downarrow d_\downarrow\colon H\to H.
$$
Let $\iota\colon T\oplus N\to H$ be the inclusion and
$\pi\colon H\to T\oplus N$ the projection. Then
$$
        \pi B\iota=
        \begin{pmatrix}
             0&c_\downarrow Q\\
             c_\uparrow P&0
        \end{pmatrix}.
$$
The two images lie in different summands, so
$\rk(\pi B\iota)=\rk P+\rk Q$. The same argument on
$H_{g-1}\oplus H_g$ gives the same rank by \eqref{reflected}.

If $g\ge2$, the distance from $1-g$ to $g-1$ is at least two.
Since each first differential changes the grading by one, the
restriction of $B$ to the four summands followed by projection
back to them is block diagonal with these two blocks. For $g=1$
the two pairs share $H_0$, and we use only the first pair. Hence
\begin{equation}\label{app-rank}
       \rk B\ge c_g(\rk P+\rk Q)\ge c_g\dim T.
\end{equation}

Now put $H=\KHI(S^3,K)$. By \cite[Theorem~1.4]{BLY} we have an
exact triangle
$$
         H\xrightarrow{\ A\ }H\longrightarrow I^\sharp(\bbc)
                 \longrightarrow H.
$$
We check the convention for $A$. In \cite[Definition~2.8]{BLY}
the two endomorphisms are
$$
  (\psi^\mu_{\pm,-1})^\vee(\psi^{-1}_{\pm,\mu})^\vee
  =(\psi^{-1}_{\pm,\mu}\psi^\mu_{\pm,-1})^\vee .
$$
The maps inside the parentheses on the right are the first
differentials of \cite[(6.2)]{LY2} at $n=-1$ on the group for
the oppositely oriented exterior. Thus $A$ is the transpose of
a sum $B$ on that group with both coefficients nonzero. Apply
\eqref{app-rank} to the knot in $-S^3$, identified with the
mirror knot in $S^3$. By \cite[Proposition~4.7(2)]{TY} and Alexander
symmetry, the bottom term there has dimension
$\dim\KHI(S^3,K,g)$. This is unchanged if the sutures are also
reversed. Since transposition preserves rank, we obtain
$$
                 \rk A\ge c_g\dim\KHI(S^3,K,g).
$$

By exactness, $I^\sharp(\bbc)$ is an extension of $\ker A$ by
$\coker A$. Consequently
\begin{equation}\label{complex-rank}
             \dim_{\bbc} I^\sharp(\bbc)=2\dim_{\bbc} H-2\rk A .
\end{equation}
On the other hand, by \cite[(1.1)--(1.2)]{BLY},
$$
 \dim_{\mathbb F_2}I^\sharp(\mathbb F_2)
       =2\dim_{\mathbb F_2} I^\natural(\mathbb F_2),\qquad
 \dim_{\bbc} I^\natural(\bbc)=\dim_{\bbc} H .
$$

For either version $I$ of singular instanton homology the universal
coefficient theorem gives
$$
 \dim_{\mathbb F_2} I(\mathbb F_2)-\dim_{\bbc} I(\bbc)
          =2\dim_{\mathbb F_2} I(\bbz)[2].
$$
Indeed, each cyclic summand of even order in integral homology
contributes one dimension to the tensor product and one to the
$\operatorname{Tor}$ term in the adjacent degree. The free summands
contribute equally over the two fields. Applying this formula to
both versions and using \eqref{complex-rank}, we obtain
$$
 \dim_{\mathbb F_2} I^\sharp(\bbz)[2]
       =\rk A+2\dim_{\mathbb F_2} I^\natural(\bbz)[2].
$$
The result now follows from the bound on $\rk A$ and the
nonvanishing of the top term \cite[Proposition~7.16]{KM}.
\end{proof}

\appendix
\section[Alternative proofs]{Alternative proofs for the mixed cube and partial fillings}\label{app:blsy}

We use the notation of Section~\ref{sec:region}.
Section~\ref{subsec:coordinates} gives the dual surfaces used
there. In Sections~\ref{subsec:annular}--\ref{subsec:positive}
we give alternative proofs of the assertions of
\cite[Theorems~6.10, 6.16 and~7.2]{BLSY} used here.
We construct a common closure with one boundary strand at
each meridian and realize changes of closure by surgeries.
As in \cite[Section~5]{TY}, we compare the two signs on
their common faces before cancelling the auxiliary vertices.
We apply \cite[Sections~7--8]{Ye} one coordinate at a time.
Only the positive surgery cube requires simultaneous
operators for the full list.

Section~\ref{app:fillings} gives another proof of
Lemma~\ref{special}. It also checks the sign in
\eqref{relative-tangle} and the common choice of cuts in
Section~\ref{sec:one}. Both checks apply directly to the
cube of \cite{BLSY}. In Section~\ref{app:small} we prove
Lemma~\ref{small} using only parts~(i) and~(ii) of
Lemma~\ref{special} and the disk decomposition.

\subsection{Disk labels and surface coordinates}\label{subsec:coordinates}

Here is the identification of \cite[(2.11)--(2.12)]{BLSY},
following \cite[proof of Proposition~3.1 and Figure~9]{BLYdiagram}.
For a choice of signs $\delta_p$ the corresponding summand is
the top summand for the union of the $\delta_p\Delta_p$.
Indeed the doubled degree of each oriented disk is at most one,
so their sum is maximal precisely when every disk has degree
one in its chosen orientation. By \cite[Proposition~4.7]{TY}
this is the group obtained by cutting along these disks.

The resulting balls correspond to the attaching circles. With
the normal to $\Delta_p$ pointing from the lower to the upper
ball, cutting along $-\Delta_p$ joins the two suture strands
at each end on both balls, while cutting along $\Delta_p$
continues them separately. Thus a circle with no joins gives
two sutures, and one with $a>0$ joins gives $a$ sutures, one
for each interval between consecutive joins. The group is a
line precisely when every ball has one suture and is zero
otherwise \cite[proof of Proposition~3.1]{BLYdiagram}.
This requires one negative sign on each attaching circle.
Consequently each generator $\bmx$ gives a line with label
$-1$ at its crossings and $1$ elsewhere.

We orient $m_i$ as in Section~\ref{sec:region}. It is the
meridian of the arc directed from the positive face to the
negative face and is the oriented suture after drilling
\cite[Remark~2.2 and (2.9)]{BLSY}. Throughout the appendix
we use the convention following \cite[(9.16)]{BLSY},
$$
 \bd S\cdot m_i
 =-\langle\operatorname{PD}[m_i],[S,\bd S]\rangle .
$$
To see the order of the tangents, straighten $S$ near the
boundary and push $m_i$ slightly into the interior. If
$\nu$ is the outward normal, the pairing on the right
before the minus sign counts the frame
$(\nu,t_{\bd S},t_{m_i})$. Thus $\bd S\cdot m_i$ counts
the ordered pair $(t_{m_i},t_{\bd S})$ on the oriented
boundary.

We choose surfaces $S_i$ with disjoint boundaries such that
$\bd S_i$ crosses $m_i$ once positively and misses the other
meridians.

Write $Y=M(\mathcal R)$ for the arc exterior. Cutting $\bd Y$
along the meridians gives a sphere with two holes for each arc.
Join each pair of holes by an arc, successively, disjoint from
the earlier arcs. Each cut joins two distinct boundary components
and leaves the surface connected. Match the endpoints in each pair
when regluing. This gives disjoint dual curves
$l_i$ on $\bd Y$, oriented so that $l_i\cdot m_j=\delta_{ij}$.
We may need to change these curves to make them bound in $Y$.
In $H_1(Y)$ write $[l_i]=\sum_j a_{ij}[m_j]$. The matrix
$(a_{ij})$ is symmetric. Indeed the classes
$[l_i]-\sum_j a_{ij}[m_j]$ on $\bd Y$ bound in $Y$ and so have
pairwise intersection zero.

For a column $v=(v_j)$, a twist along a curve disjoint from the
meridians of class $\sum_j v_j[m_j]$ changes the matrix by
$\pm vv^t$. Indeed its intersection with $l_i$ is $\pm v_i$. Use parallels of
$m_j$ and band sums of parallels of $m_j,m_k$ on the cut sphere.
Their matrices generate the integral symmetric matrices, since
subtracting the two diagonal terms from the matrix of a band
sum leaves just the two symmetric off-diagonal entries, up to sign.
Apply the twists to the whole collection until the matrix is
zero. They fix the meridians and preserve disjointness. Each
resulting curve bounds an oriented embedded surface $S_i$ in $Y$.
We allow the interiors of different surfaces to intersect.
Each boundary meets the meridional suture $m_i$ and hence also
the original suture. Choose the band feet away from these
intersections. In the construction of the integer sutures, twist
only in small collars in which the corresponding $S_i$ is the
only surface present.

Here is why these coordinates suffice. The exterior of all the arcs
is a handlebody with a ball for each attaching circle and a
$1$-handle with cocore $\Delta_p$ for each crossing
\cite[proof of Proposition~3.1]{BLYdiagram}. Hence the disjoint disks $\Delta_p$
span relative second homology. For any of the suture systems on
this handlebody, differences of surface degrees are linear in the
relative class. Indeed, make the disks weakly admissible by a
boundary isotopy and represent a class by signed parallel copies
of the disks. The degree of this union is the signed sum up to an
additive constant by \cite[Proposition~4.7(2)--(4)]{TY}.
The boundary is connected, so any representative of the class
gives the same differences. For the zero class compare with two
oppositely oriented copies of one disk. This also proves that every
relation among the disks holds on differences. Since the meridians
are a basis, the $S_i$ form the dual basis in relative homology.
In particular the degree of a surface missing $m_i$ is independent
of the $S_i$ coordinate.

\subsection{The two bypasses at a meridian}\label{subsec:annular}

We give an alternative construction of the special closure in
\cite[Section~6]{BLSY} for the surfaces just chosen. Only $S_i$
meets a small annulus about $m_i$, and it has just one strand
there. We make all choices before restricting to any face.

Put the twists in the outer part of the annulus. Give its
inner part $[-1,1]\times(\mathbb R/\bbz)$ positive coordinates
$(x,\theta)$ on $\bd Y$, with $x$ increasing from the positive
face to the negative face. Before the band sums the positive
region lies on the side of smaller $x$. Its oriented boundary
$m_i$ therefore runs towards increasing $\theta$. This
also gives the meridian orientation directly. If $r$ is
the radial coordinate about $T_i$, the outward normal of
$Y$ is $-\partial_r$, so $(\partial_x,\partial_r,\partial_\theta)$
is a positive frame in the ambient manifold.
The strand of $\bd S_i$ runs towards decreasing $x$, since
in the convention of Section~\ref{subsec:coordinates} we have
$$
        \bd S_i\cdot m_i
          =\det(\partial_\theta,-\partial_x)=1 .
$$

After the band sums take the straight sutures at $0$ and
$1/2$, directed towards decreasing and increasing $x$,
respectively, as in \cite[Figures~3--4]{BLSY}. Put the strand
in the strip $0<\theta<1/2$. The two bypass arcs run in the
direction of increasing $x$ and make one turn in the direction
of increasing $\theta$. They start at heights $0$ and $1/2$,
respectively. Denote them by $P$ and $N$. For maps on
$\SHI(Y,\gamma)$ the contact attachments are read on
$(-Y,-\gamma)$.

We record the local suture calculation. Number the three
intersections along an attaching arc. Write $l_j,r_j$ for the
ends of the $j$th suture segment on the left and right of a
thin disk about the arc. Outside the disk $r_1$ runs to $l_3$.
The two resolutions in the bypass triangle
\cite[Section~4]{BS}, \cite[Figures~5--6]{BLSY} have pairings
$$
 \begin{array}{c|ccc}
 \text{forward}&l_1r_3&l_2l_3&r_1r_2\\
 \text{third}&l_1l_2&r_2r_3&r_1l_3 .
 \end{array}
$$
In the strip cover, if the arc starts at height $b$, the two
forward paths $l_1r_3$ and $l_2l_3r_1r_2$ run from $b$ to $b+1$
and from $b+1/2$ to $b+3/2$, respectively. The middle segment
$l_3r_1$ of the latter path has constant height in this lift.
Thus both signs give the same additional twist. In the third
resolution $r_1l_3$ closes to a meridian. For $P$ the other two
arcs return along the two bands used to make the integer sutures.
Retracting them along the bands restores the drilled sutures.

\smallskip
\noindent\emph{The two extensions of $S_i$.}
As in \cite[Figures~13--14]{BLSY}, bend the strand across the
suture at $0$ and back near either end of the strip, outside the
bypass disks. Attach a temporary contact one-handle at the two
crossings nearest the inner annulus. A band through this handle
joins the short transverse intervals of the strand at the feet.
Their intersection signs are opposite, so the band is oriented.
It separates a local circle, returning through the handle and
missing the sutures, from the remaining boundary circle. We call
the latter the exterior circle of $S_i$.

Use two parallel copies of the local circle. For $P$ take the
strand around the endpoint at $0$, crossing this suture and
returning to the strip on the other side of the bypass arc.
For $N$ do the same at the opposite end on the suture at $1/2$
\cite[Figure~7]{BLSY}. To see that the detours can be made
disjoint, take the two strands near the opposite edges of the
strip $0<\theta<1/2$. In the strip cover pass just below the
initial endpoint of the lift of $P$ starting at $0$, and just
above the terminal endpoint of the lift of $N$ ending at $1/2$.
Return each strand to its original level as soon as it clears
the corresponding disk. The detours lie in disjoint collars
of the two edges. Each has zero additional winding and two
suture intersections,
which we call marks. Each displaced strand misses the attaching
disk of its own sign. Keep the exterior circle fixed. Denote
the resulting surfaces by $S_i^+,S_i^-$. In any other direction
we leave both surfaces unchanged.

Here are two consequences of this choice. First, identify the two
outputs with the same once-twisted annulus relative to its ends.
The cancelling contact handles change the sutures in the
attaching disk, away from the displaced strand. After straightening
the sutures, a lift of the strand has its ends in the same original
strip. Exactly one lift of each outgoing suture separates its ends.
Since there are just two marks, the strand crosses these lifts
once each, in the order in which they separate the ends. Thus
the marks correspond on the two outputs. Slide them along the
sutures until they agree. In each of the two disks cut out by
the sutures we now have disjoint arcs with the same pairing
of endpoints. They are isotopic relative to the boundary of
the disk. Align the parallel returns in the handle.
Extending in a boundary collar gives an identification $\kappa$
of the negative output with the positive one matching the two
surfaces. It is fixed away from this annulus and its return strip.

Second, the incoming doubled degree for $S_i^-$ is two less than
that for $S_i^+$. Indeed, the tip of the first detour follows the
suture at $0$, and the second goes against the suture at $1/2$.
These are the positive and negative stabilizations of
\cite[Figure~4]{TY}. To start with a weakly admissible surface,
first give the return a common pair of marks by pushing a short
interval across the adjacent suture and back. Now apply
\cite[Proposition~4.7(3)]{TY} to the two detours. Starting instead
with either displaced circle, adding the common marks is the same
stabilization on the return. Its contribution cancels in the
difference. We omit these extra marks from the construction.

\subsection{A common gluing}\label{subsec:gluing}

Attach both bypass one-handles at each meridian with feet missing
the displaced circles. Write $D_i^P,D_i^N$ for their cocores.
Pair the two marks on each displaced circle and the two on
each cocore boundary. For each $S_i$ take only one copy of its
exterior circle. Give it $2d$ marks with $d$ odd by stabilizing
away from the local pieces if necessary. Pair opposite marks in
cyclic order. All pairs have opposite intersection signs.

We specify where to make the pairing arcs. In each of the two
regions between the straight sutures continue the local rectangle
to the feet of the return handle. Include the strip through the
handle next to the inner suture, wide enough to contain the
returning strands on their side. Leave the outer sides of the
bands with the exterior circles. Include both bypass handles
locally. This cuts off the inner suture of the return and an
interval of the other straight suture, with the changes at the
bypass feet. Every remaining region meets a free suture interval.
Indeed the cuts end at distinct points on the sutures, and the
outer strip of the return handle only joins regions along such
intervals.

Close the local suture interval by a free interval and use the
resulting circle and the closed local sutures as the boundary
of a connected auxiliary surface $T_i^{\rm loc}$. Use the
opposite copy of the free interval on the exterior. Gluing the
local surfaces to the connected exterior auxiliary surface along
these intervals gives a surface $T$ with the required boundary.
On each piece start with boundary collars. Continue the marks
radially inwards and join the inner ends in pairs by the cores
of separate oriented bands. Glue a connected surface of large
genus to all remaining inner boundary circles. A transverse
interval across each band closes in this surface to a loop
meeting its arc once and missing the others. In particular the
local arcs have dual loops inside their own auxiliary piece.

Glue $T\times[-1,1]$ to the enlarged sutured manifold
along the suture annuli. Denote the two boundary components
of the preclosure by $R_\pm$, with the copy of $T$ at
$\pm1$ on $R_\pm$. Each pairing arc times the interval
extends the corresponding surface by a band. The resulting
boundary curves on $R_\pm$ are its \emph{traces}. Each local circle and each
cocore gives one trace on each side. So does each exterior
circle, since alternating a boundary segment and a pairing
arc advances the even labels by $d+1$ or $d-1$ modulo $2d$,
of order $d$. Thus both extensions are admissible. In fact,
adding the pairing bands subtracts half the number of marks
from the Euler characteristic and leaves an even number of
boundary components.

On each side the local region at $i$ together with $T_i^{\rm loc}$
is connected. The complement of all these pieces is connected
because each remaining region meets the exterior auxiliary
surface. Cutting this complement along the exterior traces
leaves it connected. Indeed a dual loop for one arc of each
trace joins its two banks after cutting. Enlarge each local
piece to a subsurface $U_{i,\pm}$ with one boundary circle
by joining distinct boundary circles by bands in the cut
complement. Each such cut leaves the complement connected.
Include enough spare handles to equalize the two genera for
each $i$, reserving a one-holed torus outside for the marking.
The local traces also have connected cut complement in their
respective pieces by the same dual loop argument.

We can therefore choose a gluing $h\colon R_+\to R_-$ matching
the traces of each oriented surface and cocore, carrying
$U_{i,+}$ onto $U_{i,-}$ and fixed on the reserved torus.
Indeed, match the two banks of each labeled trace so as to
close the oriented surface. After cutting, the corresponding
pieces have equal Euler characteristics and matching boundary
circles, and we extend by the classification of surfaces. For
the exterior pieces use also the equality of the genera of
$R_+$ and $R_-$ by balance. Glue by $h$ and denote by $R$
the common image of $R_+$ and $R_-$. Take the suspension of a point in
the reserved torus and a nonseparating curve there missing
the point as the bundle set.

Adding the temporary handles does not change the relative
gradings. The old disks, moved off the feet, and the new
cocores span relative homology after the additions. The latter
are product disks of grading bound zero. Two classes agreeing
on restriction to $Y$ under Poincar\'e--Lefschetz duality
differ by a sum of these cocores. The disk argument above
applies to the enlarged handlebody. Moreover the old disks
keep their gradings under the contact one-handle identification,
since moving the handle bands from the auxiliary surface to the
sutured manifold leaves the preclosure and their extensions
unchanged. This comparison applies also on removing the
temporary handles after surgery.

\subsection{Change of closure after a bypass}\label{subsec:closure}

Close each bypass arc through its own one-handle, crossing
the handle suture once. Push the circle into the interior
with the boundary framing and denote the resulting knot by
$C_i^\sigma$, $\sigma=P,N$. Complete $D_i^\sigma$ by the
rectangle on its pairing arc and glue its two traces by $h$.
This gives a torus meeting $C_i^\sigma$ once and missing all
the other knots. The tori are disjoint.

Recall the contact two-handle map of
\cite[Section~3.3]{BScontact}, \cite[Section~4]{BS}.
After surgery with the boundary framing, cap the annulus
between the attaching circle and its pushoff by a meridian
disk of the filling solid torus. This gives a product disk,
since its boundary meets the sutures twice. Cutting along it
gives the contact two-handle attachment. Indeed cutting the
solid torus along its meridian disk leaves the ball of the
two-handle. Reversing the cut adds a contact one-handle.
A contact one-handle is the product of a band with an
interval, so we can transfer this recovered handle and the
unused bypass handle to the auxiliary product. We keep the
return handle on the sutured side. Under these identifications
the surgery map is the bypass map up to a nonzero scalar.

Fix $i$. The outgoing local auxiliary surfaces for $N$ and $P$
are each obtained from $T_i^{\rm loc}$ by adding two boundary
bands. The unused feet miss the selected strand, and the annulus
and capping disk miss the surface of the corresponding sign.
Thus its pairing arc retains its ends on the outgoing suture,
and the dual loop in the interior remains a dual. The map
$\kappa$ specifies the correspondence of the suture portions
of the two boundaries. Use the identity on the free interval.
The two marked pairs correspond by the strip calculation above.

Cut each outgoing piece along the selected arc. Both cut
surfaces are connected by the dual loops, and both have Euler
characteristic $\chi(T_i^{\rm loc})-1$. Their boundary circles
correspond, since these are obtained by following boundary
intervals and the two banks of the arc in the prescribed order.
Extend the boundary map over the cut surfaces and reglue.
Together with $\kappa$ the product of this auxiliary map with
the interval gives a single identification $\widetilde\kappa$
from the negative to the positive preclosure. It matches the
selected extensions and is fixed on the exterior and at all
other meridians.

Let $f_\pm^\sigma\colon R_\pm\to R_\pm^\sigma$ denote the
boundary identifications from the surgery description and put
$$
 h^\sigma=f_-^\sigma h(f_+^\sigma)^{-1},\qquad
 \widehat h^N=\widetilde\kappa_-^{-1}h^P\widetilde\kappa_+,
 \qquad G_\pm=(f_\pm^P)^{-1}\widetilde\kappa_\pm f_\pm^N .
$$
The two gluings on the negative preclosure are $h^N$ and
$\widehat h^N$. Pulling their comparison back to $R_+$ gives
$$
 (f_+^N)^{-1}(\widehat h^N)^{-1}h^N f_+^N
                 =G_+^{-1}h^{-1}G_-h .
$$
The handle transfers and the matching of the arcs are local,
so $G_\pm$ is supported in $U_{i,\pm}$. Hence the regluing
and its inverse are supported in
$U_{i,+}\cup h^{-1}(U_{i,-})=U_{i,+}$. These sets are disjoint
for different $i$ and miss the marking.

We use the two-handle description of the change of closure
\cite[Sections~4 and~9.3.1]{BSnat}. This allows us to make the
comparison using only surgeries on connected manifolds.
Both gluings take the oriented traces of the selected extension
to their prescribed partners. On $R_+^N$ the change from $h^N$
to $\widehat h^N$ is given by $(h^N)^{-1}\widehat h^N$, with
the direction of gluing as in \cite[Section~3.2]{LiK} and
\cite[Interlude~4.1]{BSnat}.
It preserves the oriented local trace of $S_i^-$ and is the
identity off the indicated local piece. The exterior traces
and both choices of traces at every other meridian are outside
this piece.

Isotope the change of gluing to fix a collar of the local trace.
Indeed its restriction to the trace is an orientation preserving
circle map, and, after straightening it there, we can straighten
a smaller collar on both sides. A twist along the trace can be
put on a parallel curve. Cut the local piece along the trace.
By the Dehn twist generators for a surface with boundary fixed
pointwise, the change of gluing is a product of twists of either
sign about curves in the interior of the cut surface. Thus the
twisting curves miss all the prescribed traces. The isotopy
can be included in the identification of the outgoing collar,
preserving the trace as an oriented curve.

Write $N$ and $P$ also for the negative and positive surgery
outputs. Using $\widetilde\kappa$ to identify the preclosures,
we obtain a diagram
$$
                  N \xleftarrow{\ a\ } Q
                    \xrightarrow{\ b\ } P .
$$
Here and below a letter on an arrow also denotes its map.
To construct $Q$, put the twisting curves at distinct levels in
the collar of $R$, in the order of the factorization, and do
the $+1$ surgeries for the negative twists. The map $a$ undoes
these surgeries by $-1$ surgeries on parallel copies. The map
$b$ does the $-1$ surgeries for the positive twists, followed
by the identification with $P$. All framings are relative to
the levels. We can insert a twist and its inverse on a
parallel pair if necessary so that both links are nonempty.
This is the construction of $X_-,X_+$ in
\cite[Section~4]{BSnat}, with the auxiliary diffeomorphism
$\psi^C$ of \cite[Section~9.3.1]{BSnat} equal to the identity,
since the comparison fixes the marking. In particular $Q$
is another marked closure of the same output. On the
distinguished summands both maps are isomorphisms and
$ba^{-1}$ is the canonical identification up to a unit
\cite[Theorems~9.8, 9.10 and Definition~9.9]{BSnat}.

In the collar all the selected surfaces are products on their
traces. The two surgery links miss these products. Thus the
surface on $Q$ goes to $S_i^-$ on $N$ and to $S_i^+$ on $P$,
where we use the same notation for the closed extensions.
For $j\ne i$ the same construction carries either extension
of $S_j$ unchanged. In particular the same $Q,a,b$ work for
all these choices. We can perform the construction at several
meridians in any order. In the collar use the disjoint local
pieces times the interval. Off the collar the identifications
are the local handle transfers and the maps
$\widetilde\kappa$ above. These too have disjoint supports
at different meridians. Fix these identifications, including
product coordinates near the boundaries of their supports,
once and for all.

\smallskip
\noindent\emph{The third surgery.}
We check the framing used when taking the positive cofibers.
In the disk for $P$ the one-handle carries the two suture
segments $l_1r_3$ and $r_1l_3$. The attaching circle $C$ goes
from the first foot to the third and back through the handle,
crossing $r_1l_3$ there. Compression along $C$ gives the
forward resolution above.

For the $+1$ filling relative to the boundary framing take
coordinates $(u,v,t)$ with $u$ along $C$, $v$ to its left on
the boundary and $t$ outward. An outer arc crossing from
$v<0$ to $v>0$, followed by the reverse inner arc, goes
clockwise in the $(v,t)$ plane. It differs from the inner
arc by a negative meridian. The sum of the meridian and
the surface longitude bounds a disk in the filling, so moving
the outer arc inwards inserts one positive trip along $C$.
The opposite crossing inserts the reverse trip.

Starting at $r_1$, the segment $r_1l_3$ crosses from right to
left. Its new passage through the handle from the third foot
to the first cancels the original one across the strip between
them. The middle segment $r_2l_2$ now goes through the handle
once. The cocore meets just this segment and $l_1r_3$, once
each. Cutting along it pairs $l_1$ with $l_2$ and $r_2$ with
$r_3$, leaving $r_1l_3$. This is the third resolution. The
cut and the cancellation take place off the displaced strand.
Transfer the product handle to the auxiliary surface as above.
We obtain a closure of the drilled term, with the same surface
extensions up to the boundary isotopy retracting the bands.
The operations take place in disjoint neighborhoods in the
different directions.

\subsection{Signed intervals and their restrictions}\label{subsec:surgeries}

We keep the two surgery outputs distinct until we have
constructed all the higher maps. This gives a version of
the comparison in \cite[(5.7)--(5.8)]{TY} using connected
surgery cobordisms. In each direction take the four arrows
$$
 \begin{array}{ccc}
 0&\xrightarrow{\ p\ }&P\\[-2pt]
 {\scriptstyle c}\downarrow&&\uparrow{\scriptstyle b}\\[-2pt]
 N&\xleftarrow{\ a\ }&Q .
 \end{array}
$$
Here $0$ is the incoming closure, $p,c$ are the positive
and negative bypass surgeries, and $a,b$ are as above.
There are two sources $0,Q$ and two targets $P,N$.
In particular no two arrows in this diagram are composable.
The second summand on the right of Figure~\ref{fig:cancel}
arises only when we invert the block corresponding to $a$
in the cancellation of $Q$ and $N$.

Take the product of these diagrams over $\mathcal R$.
An interval consists of one arrow in each changing coordinate
and a fixed vertex in every other coordinate. It is an ordinary
cube. Each arrow is a two-handle cobordism, possibly with
several handles. In an interval the framed links for different
arrows lie in disjoint regions of the initial manifold. They
are the bypass knots or the links at the levels of $R$ just
constructed. Use the product bundle set as in
\cite[Construction~7.10]{Ye}. Fix normal coordinates at
the marking and use the same clutching loop generating
$\pi_1(SO(3))$ on the normal circles. Use the product
trivialization off these neighborhoods. All identifications
are fixed at the marking and use this trivialization elsewhere.
On performing any subset of
the surgeries, the remaining links, their framings and the
bundle identifications are unchanged. Thus the collared
cobordism of a subinterval is specified by that subinterval,
including its fixed vertices. A subdiagram obtained by
keeping some vertices and arrows in each factor retains
the whole interval of each of its comparable pairs.
Restriction of triangular matrices to these entries therefore
preserves sums and products.

Here are the hypotheses for applying
\cite[Definitions~7.8, 8.18 and Theorem~8.21]{Ye}.
Keep a parallel copy of $R$ outside all surgery regions and
a point in the common product part. The bundle is odd on this
copy, also after any subset of surgeries. All manifolds are
connected and all the cobordisms meet both ends. Take trivial
subgroups. They stay trivial under composition, by the
Mayer--Vietoris sequence since restriction in $H^0$ to the
connected gluing boundary is onto.
On any one interval use the almost complex structures of
\cite[Example~7.9]{Ye} for its framed link. Attach all the handles
of one arrow together in the union of their surgery
neighborhoods. Use the Legendrian approximations
and the framing adjustments there, with an overtwisted disk
in a small ball for each component. Transport the data back
under the ambient isotopies. Each arrow is a single cobordism in
\cite[Construction~7.11]{Ye}.

\smallskip
\noindent\emph{Common families and orientations.}
Use the family construction of
\cite[Constructions~7.11, 7.14 and the proof of
Theorem~8.21]{Ye} on the intervals. We describe the choices
since an agreement of the edge maps on homology alone would
not suffice. Fix the end data at each vertex. Use one family
for each interval, with the coordinates in the order of
$\mathcal R$. On a broken parameter face use the ordered
product for its successive subintervals. Further breaking
gives the same ordered list from either face. On subdivision
faces use the restriction of the same family on the two sides.
Thus one can choose the data inductively, first on the boundary
and then relative to its collars in the interior, using
\cite[Propositions~5.1, 5.23]{Ye}. Equivalently, one makes
the choices for each cell only once, identifying all copies
of a cell, including the faces omitting an intermediate vertex.
The product identifications above give the same boundary
prescriptions. There are only finitely many intervals.
We use this construction also on the positive link cube,
including the families for its surgery triangles.

We use fixed reference connections and orientation lines at
the vertices \cite[Sections~3.8--3.9 and~5.1]{KMorient}.
The almost complex structures used on different intervals
need not coincide at a vertex. They give conventions for the
orientations and parities. The equations for a fixed metric,
bundle and perturbation are the same. For a prescribed metric
one can orthogonalize an almost complex structure by the
positive change of metric, compatibly with restriction to
product collars.

Write $A_v$ for the distinguished summand at any vertex $v$.
Identify $N,Q$ with $P$ projectively by the marked changes
of closure. Filling all meridians in a fixed order gives
$t_v\colon A_v\to\bbc$. For each of the four arrows
$e\colon v\to w$ we have, before inserting incidence signs,
$$
                       t_we\doteq t_v\ne0 .
$$
Indeed $a,b$ are changes of closure and $p,c$ give the two
bypasses under these identifications. The filling maps are
onto by \cite[Lemma~3.8]{enhanced}. Fill the changing direction
first for a bypass and use \cite[Remark~3.7]{enhanced}.
Disjoint fillings commute up to units by \cite[Lemma~3.14
and Theorem~6.2(1)]{Li}. The uniform choice of large twists is
verified in the proof of Lemma~\ref{special} using the ranges on single
edges. These facts involve no higher maps.

Choose the parity at $v$ so that $t_v$ is even. Every arrow
is then even. On an interval this changes the parities from
\cite[(6.1)--(6.6)]{Ye} by at most one common shift, since
the arrows are nonzero on homology. Use a line of that parity
on the right for a common shift. Choose representatives of
the $t_v$ and scale the arrows so that $t_we=t_v$.
On each interval this is a vertex rescaling. Indeed the two
composites around a square agree on homology before inserting
incidence signs. Postcomposition with the filling at its
terminal vertex gives equal products of the rescaling factors
since the initial filling is nonzero. Any two paths are related
by interchanges of consecutive steps.

To check the higher maps, compare two occurrences of the
same subinterval using the fixed end lines. By the
$I$-orientation convention of \cite[Definition~3.9 and the
preceding discussion]{KMorient}, one orientation at the
reference ends fixes the orientations for all limiting
connections and all relative classes. Thus the two choices
differ by one sign on the fixed cobordism. The sign is constant
over its connected parameter family. Use the same parameter
orientation in both occurrences. At a fully broken parameter
the gluing of determinant lines makes this sign the product
of the comparisons on a path of edges
\cite[Section~3.9]{KMorient}, \cite[(6.4)]{Ye}.
This compares orientations even if the broken moduli space
is empty. The vertex rescalings telescope along that path.
On each edge the resulting factor is one, by the normalization
and nonvanishing above. Hence it is one for the entire family.
This argument applies to the oriented sums of cells in
\cite[Construction~7.7]{Ye}. With common insertions the normal
orientations of the cut-down conditions are identical, so
the same comparison applies.

\subsection{Surface operators on signed faces}\label{subsec:operators}

For a fixed $i$ use the following two subdiagrams, leaving
all other coordinates free. In the first use only $0\to P$
at $i$, with the positive extension. In the second use
$$
              0\xrightarrow{\ c\ }N\xleftarrow{\ a\ }Q
                              \xrightarrow{\ b\ }P .
$$
Use the negative extension at $0,N$, the matching surface
at $Q$ and the positive extension at $P$. The arrows at $i$
carry these surfaces by products in the complements of their
surgery links. In the other coordinates all four arrows
carry either choice by products.

On the common initial face we need the two operators to
commute up to triangular homotopy. The extensions may
coincide on part of this face. First choose
the positive representatives in general position, including
the full list on the positive link cube. Take perturbations
small enough to stay off the specified surgery links. For the second
subdiagram fix the outgoing positive representative, carry
it back across $b$, across $a$ and back across $c$. Use the
product identifications in the surgery complements. Thus the
two subdiagrams have exactly the same representative at $P$.
On the initial face the two incoming representatives separately
satisfy the product condition for all transverse arrows.

Write $Z$ for the incoming negative extension. Take a small
parallel copy $Z'$ of $Z$ in general position with the positive
extension, $R$ and the point. Indeed, a tubular neighborhood
of $Z$ misses all the transverse surgery links. Choose a common
regular value of its normal coordinate on the other surfaces
and their intersections, avoiding the marked point. We may take this value nonzero and
arbitrarily small. The region between $Z$ and $Z'$ is a
product, which we carry unchanged over the initial face.
The changes of closure in the transverse directions are
supported off this product.

Let $A,B,B'$ be the operators on this face for the positive
extension, $Z$ and $Z'$, respectively. We apply
\cite[Theorem~8.21]{Ye} to the positive extension and $Z'$
together on each interval. With the common choices below
this gives a triangular homotopy between $AB'$ and $B'A$.
We then compare $B$ and $B'$ by varying a single section,
keeping the cobordisms and the surgery times fixed.

\smallskip
\noindent\emph{The choices on common faces.}
As in \cite[Section~5.3]{TY}, we choose the sections before
passing to the distinguished summands. Each interval of
Section~\ref{subsec:surgeries} is a cube of connected
cobordisms. Keep the families without insertions fixed.
On the intervals and the positive surgery families use the
translated cylinders, cutoffs and relative
perturbations of \cite[Theorems~8.20--8.21]{Ye}, once on
each common cell relative to its faces. Fix the equations
independently of the interpolation parameters as in
\cite[Definition~8.12]{Ye}. On the initial face use the same
metrics, cutoffs and perturbations of the equations for the
two lists consisting of $Z$ alone and $Z'$ alone.

Use one label for each shared insertion $p$. At $P$ the
surface in direction $i$ has one label. At $0$ use separate
labels for the positive extension, $Z$ and $Z'$. The list
for $A$ and $B'$ uses the same positive label as the first
subdiagram. Each label occurs at most once in a list.
Within each list put the representatives and all auxiliary
arcs, connecting paths, witness curves and other boundary
curves in general position across distinct labels
\cite[Construction~8.4 and Definition~8.12]{Ye}. Use the
same data wherever a label recurs. On a product cylinder
make these choices in the three-dimensional projection and
translate the data with the insertion. Take the neighborhoods
small enough to preserve the intersection pattern of these
unions, also after projection.

Subdivide the combined parameters as in
\cite[Construction~7.14 and the proof of Theorem~8.21]{Ye}.
Record the successive blocks of equal times, up to common
translation. A zero gap joins two blocks. An infinite gap
cuts the cobordism at the vertex reached by the preceding
arrows. Joining at all the zero gaps and cutting at all the
infinite gaps determines the same ordered pieces in any
order of taking faces. For example, for successive blocks
$x,p,y$, where $x,y$ are arrows, both orders of breaking give
$$
                         M(y)M(p)M(x).
$$
Here $M(x)$ and $M(y)$ are the cobordism maps and $M(p)$
acts on the intermediate cylinder. The two orders of taking
outward normals give opposite signs
\cite[Definition~5.8]{Ye}.

For $p$ retain the cobordism parameters and its own time,
including the subdivisions at the interpolation endpoints
in the proof of \cite[Theorem~8.21]{Ye}. We call these the
reduced parameters for $p$. Erase the other insertions,
drop empty blocks and add the gaps between consecutive
surviving blocks. With $p$ at the origin, the blocks at
finite distance from $p$ are precisely those on its piece.
Thus on a broken face pull back the section from this piece,
even if it is a cylinder with no arrows. A break cutting off
only erased insertions imposes no new choice.

\smallskip
\noindent\emph{Extension of the sections.}
Use the same auxiliary curves, paths and suitable
neighborhoods for each shared insertion, as in
\cite[Constructions~8.4--8.9]{Ye}. On a collar of a breaking
face use the translated neighborhoods on the pieces. More
explicitly, on a neck $[0,q]\times Y$ use the coordinates
$\ell$ and $\ell-q$ at its two ends as in the ordered
cylinder model of \cite[Section~5]{Ye}. Restrict the
connection in these coordinates to the chosen neighborhood
on the piece carrying $p$. As in \cite[(8.11),
Construction~8.9(3) and Definition~8.12]{Ye}, we work on
the open sets where the required restrictions are
irreducible. The boundary curve argument and compactness
in that definition place the relevant connections in these
sets near the broken strata.

In degree zero use parallel transport along the chosen path.
In degree two choose a spin structure and a $U(2)$ lift with
a fixed determinant connection on the surface. Extend them
by products. For $Z'$ take the data induced from $Z$ across
the product between them. Use the translated slices of
\cite[Remarks~8.10 and~8.14]{Ye} in the common product
complement. Fix the paths, the neighborhoods and the
identifications of \cite[(8.16)]{Ye} there before subdividing
by the order of the handles. On a subdivision use the
restrictions of these data, composing the identifications
at successive endpoints. At equal handle times the slice,
the paths and the endpoint sections are thus the same in
either order. No surface changes as a handle passes the
insertion.

We specify the time identifications for $Z$ and $Z'$ before
choosing the sections. Write $L_t,L'_t$ for their squared
determinant lines at height $t$. On each finite product strip
the slice operators give a line bundle for each surface over
the product of the time interval with the corresponding open
set of configurations \cite[Construction~8.5]{Ye}.

In the translated product charts we hold the local
configuration fixed when extending data in the parameters
and prescribing their derivatives at a break. For the
counts we must also vary the height of the slice along a
solution. In a local gauge on a slightly larger product
neighborhood, let $a$ be the connection form and let
$\tau_t$ translate the cylinder coordinate $\ell$ by $t$.
Then
$$
       \frac{d^j}{dt^j}\tau_t^*a
          =\tau_t^*(\partial_\ell^j a).
$$
By the Sobolev trace theorem, translation followed by
restriction to the fixed surface is locally $C^m$ in
$(t,a)$ with values in $L^2_k$ if we take $a$ in
$L^2_{k+m+3}$ for $k$ sufficiently large. The same bound
suffices for point evaluation. Local finite-dimensional
stabilizations of the slice operators give the same
regularity for the determinant lines. Take $m>D+1$ in
terms of the dimension bound $D$ below, allowing one
derivative for the time connection. On regular solution
families interior elliptic regularity gives the required
local bounds to each finite order. In gluing gauges apply
the same estimate to the difference from the limiting
connection on the piece carrying $p$. On compact subsets
away from bubbling the translated neighborhoods have fixed
size, so the estimate is uniform in the neck length.

Choose connections in the interval direction in these
product charts before subdivision, first on pieces with
fewer arrows and only once on each identified face. On a
breaking collar pull back the line and its connection from
the piece carrying $p$. These prescriptions agree on
iterated collars since restrictions compose and translations
add. The difference of two such connections is an
endomorphism-valued one-form in the interval direction.
Subtract a reference connection and extend the differences
from the faces by the formula below. On each breaking
collar use a cutoff in its normal coordinate to recover
the prescribed pullback on a smaller collar. The agreement
on overlaps allows us to do this successively. Patch the
local choices by a partition of unity.

For the identifications in \cite[(8.16)]{Ye} use parallel
transport, writing $T_{ab}\colon L_a\to L_b$ and
$U_{ab}\colon L'_a\to L'_b$. Smooth dependence for the
transport equation on finite strips gives the required
regularity on solution families. We have $T_{bc}T_{ab}=T_{ac}$
and similarly for $U$. Each transport uses only the suitable
neighborhood of its own trace. In degree zero pull back
the evaluation bundle on a breaking collar in the same way.
No frame is transported across the long neck. With the
local configuration fixed, the pullback section is
independent of the neck length.

We choose the sections on the reduced cells to agree to
infinite order at each infinite gap with the pullback just
described. That is, in these coordinates the difference and
all its derivatives vanish at the breaking face. At a zero
gap we require equality on the common face. We make these
choices first on pieces with fewer arrows and then in
increasing dimension of the cells. With just one insertion
a break between blocks removes at least one arrow from the
piece containing the insertion. The cylinder with the
insertion alone has no gap parameter.

Here are the details of the relative extension. Work in a
product chart at a corner with incident faces indexed by $L$.
For $\emptyset\ne J\subseteq L$, let $\pi_J$ set the normal
coordinates of the faces in $J$ equal to zero and let $s_J$
be the prescribed section on their intersection. Apply
$\pi_J$ in the parameter coordinates, holding the local
configuration fixed. Thus we need no projection of a
moduli space onto its broken stratum. In the above
identifications take
$$
            \sum_{\emptyset\ne J\subseteq L}
                   (-1)^{|J|+1}\pi_J^*s_J .
$$
On a face the terms cancel in pairs except for its prescribed
section. For a breaking face the terms involving that face
are constant in its normal coordinate. The remaining terms
have vanishing normal derivatives of positive order there
by induction. This proves the asserted agreement also at
mixed corners. Use local frames pulled back from the retained
piece near breaks. The extensions patch by a partition of
unity in the reduced parameters and the configuration charts,
since they have the same prescribed restrictions and the
same jets at breaks. This construction is linear in the
boundary data. In particular a variation supported in the
relative interior of a face extends to all incident cells,
using it just once on an identified face and pulling it back
on a product face.

We check smoothness on restoring the other insertions.
This needs some care since addition of gaps need not be
smooth at a multiple break. In the coordinates of
\cite[Definition~5.8]{Ye}, put $u_j=(1+q_j)^{-1}$ for the
gaps to be added. The coordinate of the resulting gap is
$$
       w=\frac{1}{1+\sum_{j=1}^k q_j}
        =\left(\sum_{j=1}^k u_j^{-1}-(k-1)\right)^{-1}.
$$
Write the section as the pullback from $w=0$ plus a remainder.
The first term ignores this gap. Every derivative of the
remainder, including derivatives in the other variables,
is locally $O(w^N)$ for every $N$, by Taylor's formula.
Since $w\le u_j$, each derivative of $w$ in the open cell is
bounded by a power of $w^{-1}$ times a constant. The chain
rule therefore gives a smooth extension of the remainder by
zero, flat whenever any $u_j=0$. Distinct sums use disjoint
sets of gaps. Applying the argument successively, with the
other variables as parameters, proves the assertion at every
corner. In particular it applies to the extended variations
as well as to the original sections.

\smallskip
\noindent\emph{Simultaneous transversality.}
Choose a common integer $D>2+\sum_p(4-\deg\beta_p)$ for
every list, where $\beta_p$ is the class inserted at $p$.
This allows one more parameter for the comparison below.
Impose the conditions of \cite[Definition~8.12]{Ye} for
every sublist on all strata of total dimension less than
$D$, including parameter faces and lower charges. Choose
the endpoint sections jointly for all incident families.
Use their translates on the ends.
As in \cite[Construction~8.9]{Ye}, interpolate linearly with
a common smooth cutoff constant on both endpoint collars.
Subtract this interpolation from the prescribed face data
and extend the difference by the formula above, leaving
$t_p$ unchanged. The difference and hence its extension
vanish on the collars. In degree two keep the zero section
fixed throughout.

Consider a point of an unbroken stratum. For each factor
$p$ work on the smallest face containing its reduced parameter.
For a prescribed translate use the corresponding endpoint
instead. In a bundle chart at the restricted connection,
multiply each vector of a local frame by a bump function equal
to one at this point and supported away from the proper
faces. Extend these variations as above. They give arbitrary
values in the fiber at the point in the original stratum.
The map forgetting insertions need not be a submersion.
Such bumps are available at arbitrarily long finite gaps
wherever the section is free.

For the point insertion we can thus vary both columns of
a complex $3\times 2$ matrix, giving all normal directions
to each rank stratum. For a surface insertion we can vary
the value in the complex line. As each label occurs once
in the given list, these variations are independent for its
different factors. Their use in other lists imposes no
further restriction on their values in this test. Thus
the universal evaluation is transverse to every product
of the required strata.

In the first step impose transversality for every sublist
of endpoint conditions on every stratum where it occurs.
Include the translated sections on the ends and the
pullbacks on the closed endpoint collars, with their
boundaries as separate faces. The same fiber variations
work there. In the second step restrict to the transverse
locus cut out by these fixed conditions. For each remaining
factor the bump can now be supported off the fixed collars.
On a broken stratum with fixed intermediate critical points
the conditions are products of those on the pieces.

For completeness, the generic choices in each of these two
steps can be made in a single space of variations. In each
reduced cell take a countable locally finite cover, up to
the boundary, by open sets with closures in bundle charts.
In these sets take countably many bumps as above whose
nonzero sets cover the region where variations are free.
Use real and imaginary multiples of the frame vectors.
The bumps can be chosen with bounded derivatives in their
charts by using balls in Sobolev coordinates. Scale the
$n$th variation by a positive constant so that its derivatives
through order $n$ in its chart are bounded by $2^{-n}$.
Allow coefficients in $[-1,1]$ independently. By local
finiteness the sums converge locally with all derivatives,
including at the faces. Extend these sums in the same order
as above, adding the interior variations at each step. The
extension formula and the estimates at merged gaps give
continuous dependence in each local $C^k$ norm on compact
sets for the product topology on the coefficients.

On a compact subset of a stratum finitely many of the
variations suffice to span the indicated fibers. Varying
just these coefficients in the interiors of their intervals
and applying finite-dimensional parametric transversality
gives density. Transversality on compact sets, tested over
compact subsets of each smooth target stratum, is open.
Exhausting the strata in local charts gives countably many
such tests. The Baire category theorem on the product of
the coefficient intervals gives all the conditions
simultaneously.

We can now apply the compactness and gluing arguments of
\cite[Theorems~8.17, 8.20--8.21]{Ye} to each list. By the
general position choices above, a bubble point meets at
most three surface neighborhoods. If it meets a point
neighborhood, it meets no other point neighborhood and at
most one surface neighborhood. The enlarged neighborhood
used in the comparison below does not enter these lists.
Thus the lost conditions have total codimension at most
$3\cdot 2=4+2=6$ per bubble point. With $\ell\ge1$ bubbles
the remaining conditions cut out a space of expected
dimension at most $1-8\ell+6\ell<0$, which is empty by
transversality.

For the additional surgery triangle families use only the
positive list. Its representatives lie in the common product
complement, so all the section conditions at the extra
$S^3$ faces lie on the complementary cobordism, as required
in \cite[Theorem~8.21(3)]{Ye}. With the orientations of
Section~\ref{subsec:surgeries}, the counts on a common
interval with the same insertions agree, including the
higher maps.

\smallskip
\noindent\emph{Comparison on the initial face.}
We prove $B\simeq B'$ before passing to the distinguished
summands. At the two ends we use the sublists consisting of
$Z$ and of $Z'$ alone. In particular we impose no condition
for the point, $R$ or the positive extension during this
homotopy.

Let $G$ be a parameter cell for $B$, including the insertion
time modulo common translation. Use the same cell for $B'$.
At height $t$ the product between $Z$ and $Z'$ is a bordism
with boundary $-Z\sqcup Z'$. For this comparison alone take a
common neighborhood containing the two suitable neighborhoods,
the bordism and a path joining the basepoints. Pull back both
lines and their sections by restriction, working on the open
set where both restrictions are irreducible
\cite[Construction~8.9(3)]{Ye}. The spin structure, lift and
determinant connection extend across the product. Thus the
two families have the same equivariant index class. Taking
determinants, squaring and descending gives an isomorphism
$J_t\colon L_t\to L'_t$ as in \cite[(8.16)]{Ye}. Fix the
equivariant identification on the product before descent
and translate it with the insertion. Adjoining auxiliary
curves then only pulls back this identification.

On each finite interpolation strip take a neighborhood of
the product of the strip with the bordism containing both
trace neighborhoods and their auxiliary data. Pull back all
the identifications to the same open set of configurations
there. For the comparison at heights $a\le b$ in the strip put
$$
             T'_{ab}=J_b T_{ab}J_a^{-1}\colon L'_a\to L'_b .
$$
Then $T'_{ab}J_a=J_bT_{ab}$ and for $a\le b\le c$ we have
$$
       T'_{bc}T'_{ab}=J_c T_{bc}T_{ab}J_a^{-1}=T'_{ac}.
$$
This is a change of coordinates for the given section of
$L'_t$. Indeed, if its value at $t$ is $U_{at}v$ in the
original description, its coordinate in $L'_a$ for the
comparison is $(T'_{at})^{-1}U_{at}v$. Both descriptions give
the same vector at $t$, including at subdivision endpoints.
In particular the section used for $B'$ in the joint
construction with $A$ still uses only its original neighborhood.

At a zero gap the two orders use the same bordism at the
same height. At a break use $J_t$ on the piece carrying the
insertion and pull back from that piece. No transport crosses
a break. These rules agree on iterated faces by the composition
formula above and functoriality of restriction.

Write $s_t,s'_t$ for the original sections in $L_t,L'_t$.
On $[0,1]\times G$ start with the section of $L_t$ given by
$$
           (1-\rho(\lambda))s_t+\rho(\lambda)J_t^{-1}s'_t,
$$
where $\rho$ is zero near $0$ and one near $1$. The parameter
$\lambda$ varies only the section. Since $J_t$ is complex
linear, the two ends give exactly the oriented zero sets
defining $B$ and $B'$. The parameter $\lambda$ has no position
in the ordering of the handle and insertion times. Perturb relative
to these collars by the extension and transversality
arguments above, with $\lambda$ as an additional parameter.
At a break only the piece with the insertion carries
$\lambda$. Use its section there and keep the equations
on every piece independent of $\lambda$. The interval
coordinate is retained under every restriction, so the
extension formula applies with $\lambda$ fixed. In the
interior, bumps in $\lambda$ and the reduced parameters
give every value in the line. On the collars the endpoint
conditions are already transverse. A bubble can remove at
most the single condition of codimension two, so the
dimension after bubbling is at most $1-8+2<0$.

Let $d$ be the differential on the initial face. Orient
$[0,1]\times G$ with the interval first. Count the
zero-dimensional intersections with coefficient $1/2$ for
the surface. In the entry from $v$ to $w$ multiply the sign
for $B$ by $(-1)^{h(w)}$, where $h(w)$ counts the height-zero
coordinates of $w$ on this face. The resulting odd triangular
map $H$ satisfies
$$
                       B'-B=dH+Hd .
$$
Indeed, the ends of the interval give $B'$ and $-B$ in
\cite[(8.25)]{Ye}. The extra sign cancels the sign of the
vertex differential at $w$ in \cite[(7.5)]{Ye}. The subdivision
faces cancel in pairs. At a break through $u$ the parameter
factors are ordered from the outgoing end to the incoming
end. If the insertion is on the incoming piece, moving the
interval past the outgoing factor gives
$(-1)^{h(u)-h(w)-1}$. Together with the minus sign on
$[0,1]\times\bd G$ this changes $(-1)^{h(w)}$ to $(-1)^{h(u)}$,
as required for $dH$. If the insertion is on the outgoing
piece, there is no permutation. The minus sign changes the
sign of the second term in $dB-Bd$, giving $+Hd$.

Since $A$ is an even chain map,
$$
 [A,B']-[A,B]=d(AH-HA)+(AH-HA)d .
$$
The homotopy for $[A,B']$ therefore gives the required
triangular homotopy for $[A,B]$.

\smallskip
\noindent\emph{Passing to the distinguished summands.}
Totalize with $0,Q$ of height zero and $N,P$ of height one
in each coordinate. Use the signs of \cite[Construction~7.7]{Ye}
with these heights. The square of the resulting differential
vanishes since each entry of the square is calculated on
one interval. Appending an operator direction last gives
diagonal blocks $-D_0,D_1$ and an off-diagonal block $F$
with $D_1F=FD_0$. Two such directions give a homotopy between
the composites. These maps and homotopies are triangular
in the product order. When restricting to a face, let $z$
be the number of fixed height-zero coordinates and $z_j$
the number of these preceding $j$. The sign exponent in
\cite[(7.5)]{Ye} changes on $v\le w$ by
$z+\sum_j z_j(w_j-v_j)$, using heights in the formula.
This is a common suspension and a diagonal sign change,
the same for all choices of arrows.

Contract each vertex complex onto its homology over $\bbc$.
Use the same contraction at every occurrence of that vertex.
Transfer by the finite perturbation formulas in the proof
of Lemma~\ref{special} below, since off-diagonal terms increase
height. Every term between two vertices stays in their
interval. Under any such contraction with inclusion $\iota$
and projection $\pi$, a chain map $F$ transfers to $\pi F\iota$.
Compositions are preserved up to triangular homotopy by
inserting $\iota\pi\simeq1$. In particular the commutations
above hold up to triangular homotopy after transfer.

We use the splitting of \cite[(2.3)--(2.4)]{TY} in the
following form. The two diagonal operators commute on vertex
homology. Put
$$
                    T=\mu(R)+s\mu({\rm pt}),
$$
where $s$ separates the finitely many joint eigenvalue pairs
at the vertices. Let $E$ be the polynomial spectral projector
of $T$ for the value $2g(R)-2+2s$. Interpolate modulo powers
larger than the total dimension. Since $T$ is triangular,
$E$ is an idempotent chain map on the whole diagram. Its
diagonal $E_0$ projects onto the $A_v$. The matrix
$$
               L=EE_0+(1-E)(1-E_0)
$$
has identity diagonal and satisfies $EL=LE_0$. Conjugate by
$L$ to put $E$ in diagonal form and restrict to its image.
All these operations restrict to intervals. The extra surface
operators commute with $E$ up to triangular homotopy, since
they do so with $T$. Thus their compressions still commute
up to triangular homotopy whenever they were constructed
together. Indeed in the homotopy category one can move $E$
past either operator and use $E^2=E$.
On the positive cube this is the distinguished summand of
\cite[Corollary~2.8]{TY}. The joint splitting there gives the
same projector in the homotopy category, since $T$ minus its
assigned eigenvalue is nilpotent on each joint summand.
Conjugation by $L$ leaves the edges unchanged, as the vertex
differentials are zero.

\subsection{Cancellation of the auxiliary vertices}\label{subsec:cancel}

We now give the cancellation on the whole diagram. Multiply
every entry by $-u_i$ for each occurrence of $0\to N$ in
its interval. This preserves the square-zero relation since
the factors multiply under subdivision. Fix the order of
cancellation. In one direction $i$, with the other directions
still present, the differential has the following block form
in the order $0,Q,N,P$.
$$
 \mathcal D=
 \begin{pmatrix}
 D_0&0&0&0\\
 0&D_Q&0&0\\
 -u_i C&A&D_N&0\\
 B&E'&0&D_P
 \end{pmatrix}.
$$
The blocks include the incidence signs and all higher terms
in the other directions. In particular $A$ is invertible.
Its diagonal in those directions is the isomorphism $a$ up
to sign, and the rest is strictly triangular. Its inverse
is given by a finite series.

Eliminating $Q$ and $N$ adds a term to the block from $0$
to $P$ as shown in Figure~\ref{fig:cancel}. The resulting
differential on $0,P$ is
$$
 \begin{pmatrix}
 D_0&0\\
 B+u_i E'A^{-1}C&D_P
 \end{pmatrix}.
$$
\begin{figure}[!ht]
\centering
\includegraphics[page=3,width=.94\linewidth]{figures/hexagon/instanton-diagrams.pdf}
\caption{Cancellation in direction $i$. We omit the diagonal
blocks. The two arrows on the right give the summands of the
new block from $0$ to $P$. The minus sign from eliminating
$A$ cancels the one in $-u_i C$.}
\label{fig:cancel}
\end{figure}

Indeed the inclusion, projection and homotopy are
\begin{align*}
 \iota(x,y)&=(x,u_i A^{-1}Cx,0,y),\\
 \pi(x,q,n,y)&=(x,y-E'A^{-1}n),\\
 H(x,q,n,y)&=(0,-A^{-1}n,0,0).
\end{align*}
Block multiplication using $\mathcal D^2=0$ gives the chain
map identities, $\pi\iota=1$ and
$\mathcal DH+H\mathcal D=\iota\pi-1$.
In particular the edge from $0$ to $P$, up to the common
incidence sign, is
$$
                       p+u_i ba^{-1}c .
$$
The three signs in the second term give the same sign as
in the first since the source and target heights are the
same. Our choice of $-u_i$ before cancellation accounts for
the minus sign in eliminating an invertible block.

Every product in these formulas is triangular in the other
coordinates and stays in the interval between its endpoints.
Thus cancellation commutes with restriction there and leaves
the single edges in the other directions at $0,P$ unchanged.
This proves inductively the invertibility needed at every step.
After all cancellations write $D$ for the differential, with
$P$ relabeled $1$. Each changed coordinate contributes either
its positive arrow or its negative path, each at most once.
Indeed the inverse series in any direction is triangular in
all the others, and in its own direction the block $A$ uses
only $Q\to N$. Thus an entry from $v$ to $v'$ is a sum of
terms with monomials $u_U=\prod_{i\in U}u_i$, where $U$ is
a subset of the changed coordinates. Taking the constant
terms gives precisely the original positive cube.

The same formulas transport operators and homotopies.
For a positive choice at $i$ restrict to $0,P$ in that
direction. For a negative choice omit the entries using
$0\to P$ and set $u_i=1$, so that $B=0$ at its cancellation.
These conventions still allow both signs in every other
direction. They give the corresponding restrictions of $D$,
since the formulas in every transverse direction respect
these subdiagrams. On the initial and terminal faces the
transferred operators restrict to the original face operators,
with only the transverse cancellations performed. In fact
in $\pi F\iota$ the extra $Q$ component cannot contribute
to the output at $0$, and a vector at $P$ can only map to
$P$. The same reasoning applies to every entry of
the two faces, including the higher maps.

\smallskip
\noindent\emph{The targets of the bypasses.}
Use the annular identifications of Section~\ref{subsec:annular}.
Write $j_N,j_P$ for the embeddings of the two sutured outputs
in their preclosures. By construction
$\widetilde\kappa j_N=j_P\kappa$. In particular on the negative
preclosure the two gluings are
$$
             h^N,\qquad
             \widehat h^N=\widetilde\kappa_-^{-1}h^P\widetilde\kappa_+ .
$$
The comparison fixes the reserved torus, so the marked point,
the marking curve and the bundle data agree. In the notation
of Section~\ref{subsec:closure}, $ba^{-1}$ changes $h^N$ to
$\widehat h^N$. It is the canonical map between the two
marked odd closures up to a unit
\cite[Definition~9.9 and Theorem~9.10]{BSnat}.

This also identifies the excision map used in the proof of
Lemma~\ref{same}. After identifying the sutured outputs by
$\kappa$, the two closures in \cite[(6.13)]{BLSY} have the
same genus and the same marking of the sutured manifold.
Fix a generator of the one-dimensional summand of the
mapping torus in \cite[(6.6)--(6.7)]{BLSY}. By
\cite[Proposition~6.10]{LiK} the resulting excision map
represents the canonical change of closure. Thus the two
descriptions agree under the canonical identifications of
the closures. The ambiguity is a single scalar on the whole
group, since we make the comparison before restricting to
surface gradings.

The links for $a,b$ and the identifying maps are supported
away from the corresponding choices at every other meridian.
Thus the comparison holds with any other bits fixed. On
each edge the two maps are represented by $p$ and $ba^{-1}c$
between the same two vertex groups.

\subsection{The surface gradings on the mixed cube}\label{subsec:mixing}

At the remaining vertices use the positive extensions to grade
the groups as in \cite[(7.23)--(7.25)]{BLSY}. Let $\ell_i$ be
half the grading of the admissible positive extension of $S_i$
and let $\Lambda_i$ act by $\ell_i$ at each vertex. We will
find a strictly triangular even matrix $N_i$ satisfying
\begin{equation}\label{eq:operator}
          [\Lambda_i+N_i,D]+u_i\frac{\partial D}{\partial u_i}=0.
\end{equation}

We record a restriction on the matrices used below. In the
entry from $v$ to $v'$ we allow only monomials $u_U$ with
$U\subseteq\{j:v_j<v'_j\}$. These matrices form an algebra.
Indeed, the sets of coordinates changed on successive pieces
of an increasing path are disjoint. The inverse of a matrix
with identity diagonal also lies in this algebra, by the finite
geometric series. The same restriction holds for the
transferred operators and homotopies by the formulas of
Section~\ref{subsec:cancel}.

Write $D_+$ and $D_-$ for the two restrictions just described.
They agree on $v_i=0$ and $v_i=1$. We have a surface operator
on each, with the two operators commuting up to triangular
homotopy on the initial face and agreeing on the terminal
face.

On $D_\pm$ let $A_\pm$ act by half the eigenvalue on each
generalized eigenspace of its surface operator, as in
\cite[Theorem~2.7 and Corollary~2.8]{TY}. More explicitly,
apply a polynomial equal to half of each diagonal eigenvalue
modulo a sufficiently high power of its linear factor.
Indeed, evaluating the product of the vertex characteristic
polynomials on the operator gives a strictly triangular
matrix, hence a nilpotent one. Thus interpolation works also
over the polynomial ring in the remaining variables.
The maps $A_\pm$ are even triangular chain maps. Write $\Pi_0$ for projection to $v_i=0$.
Their diagonals are $\Lambda_i,\Lambda_i-\Pi_0$.
Indeed, the calculation with the two detours gives a difference
of two in the doubled degree at $v_i=0$. The return and the
detours are unchanged by all transverse surgeries. At $v_i=1$
the extensions agree.

On the common faces $A_--A_+$ is homotopic to $-\Pi_0$.
To see this, the two systems of spectral projectors commute up
to triangular homotopy by the joint action above. After shifting
the labels as indicated, a product of unmatched projectors
vanishes on the vertices. It is idempotent up to homotopy and
strictly triangular, hence nilpotent. To see explicitly that the homotopy
respects the restriction on monomials, write $F$ for this
product and $d$ for the face differential. If $F^m=0$ and
$F-F^2=dK+Kd$, then
$$
 F=d\left(\sum_{j=0}^{m-1}F^j K\right)
       +\left(\sum_{j=0}^{m-1}F^j K\right)d .
$$
Here $K$ is obtained by commuting the projectors using the
transferred homotopy. Summing against either resolution of the
identity identifies the matching projectors up to homotopy.

Extend the two homotopies by zero across intervals changing $i$.
Subtracting $D_-H+HD_-$ from $A_-$ for this extension $H$ makes
the two equalities on the faces exact and leaves the diagonal
unchanged. We can now use $A_+$ and $A_-+\Pi_0$ as the two
restrictions of one matrix $\Lambda_i+N_i$. On an interval
changing $i$ take the positive entry plus $u_i$ times the
negative entry. This rule preserves products, since exactly
one factor in a subdivided interval changes $i$.
The commutator of $\Lambda_i+N_i$ with $D$ is zero on
the positive restriction. On the negative
restriction it is $[\Pi_0,D_-]$, the negative of the part changing
$i$. This proves \eqref{eq:operator}.

\smallskip
\noindent\emph{All the coordinates.}
Choose numbers $c_i$ linearly independent over $\mathbb Q$ and put
$$
 \nabla U=\sum_i c_i\left([\Lambda_i,U]+
                     u_i\frac{\partial U}{\partial u_i}\right),
 \qquad N=\sum_i c_iN_i.
$$
Then $\nabla D+[N,D]=0$. An entry with monomial $u_U$ from degree
$\ell$ to $\ell'$ has weight $\sum_i c_i(\ell_i'-\ell_i+\ind{i}{U})$.
Weight zero means exactly that the negative choices lower the
corresponding half gradings by one and all other gradings are
preserved.

Under $D\mapsto PDP^{-1}$ the equation is unchanged if we replace
$N$ by $PNP^{-1}-(\nabla P)P^{-1}$. Define the length of an entry
from $v$ to $v'$ to be $|v'|-|v|$. In order of increasing length
$r$ take $P=1+U_r$, where $U_r$ consists of the nonzero weight
components of $N$ of length $r$, each divided by its weight.
This removes just these components at length $r$ and leaves all
shorter entries unchanged. After finitely many steps $N$ has
weight zero. For every nonzero weight $w$ we now have
$wD_w+[N,D_w]=0$. Since the commutator increases length, a
shortest nonzero entry of $D_w$ is impossible. All the
changes of basis lie in the algebra above,
since taking a weight component preserves the allowed monomials.
This gives the required simultaneous grading. The vertex
differentials vanish, so the conjugations leave every edge
unchanged.

Finally, on the all-positive cube the closed extensions miss
all surgery curves. They may be put in general position in the
common three-dimensional complement and carried by products.
Thus \cite[Theorem~8.21(3)]{Ye} and \cite[Corollary~2.8]{TY}
give a simultaneous grading on the positive surgery model.
Both models come from the same positive cube. Indeed at
$u_i=0$ for every $i$ the cancellations retain its differential,
and we used the same families there for the joint operators.
The inclusion of the joint splitting followed by projection
to our distinguished summand induces the identity at each
vertex after the common choice of bases. Totalizing this
comparison on the vertex homology models and composing with
the triangular changes above gives a triangular chain map
with identity diagonal. Both differentials
preserve every coordinate, so the degree zero component of this
map is still a chain map with identity diagonal, hence invertible.
Restriction gives a graded chain isomorphism on every positive
face. We use this choice of mixed cube throughout.

\subsection{The positive faces}\label{subsec:positive}

Fix the bits in $P=\mathcal R\setminus J$ and take the positive
cube in $J$. Its homology is the instanton group with integer
sutures at the indicated twists in $P$ and meridional sutures
in $J$, up to one translation in the simultaneous surface gradings.
Here is the argument for \cite[(7.7)]{BLSY} on this face.

By the comparison just proved, we can work in the surgery model.
Perform the positive surgeries specified by the fixed bits in $P$.
The remaining diagram is the surgery cube in $J$ by restriction
\cite[Remark~7.12]{Ye}. The closed grading surfaces,
the closure surface and the marked point miss the remaining
surgery curves and their cobordisms are products.
Take the cofibers in $J$ in decreasing order. The surgery triangle with these operators
\cite[Theorem~8.21(3) and Remark~7.18]{Ye} identifies the result
with the third surgeries on each simultaneous generalized
eigenspace. The tori obtained from the positive bypass
cocores in $J$ survive the surgeries in the fixed directions. Puncturing them gives surfaces
bounding the extra meridians, so the extra bundle set can be
removed as in \cite[Remark~7.19]{Ye} and \cite[Section~4.2]{TY}.
Equivalently the two bundle sets give the same second
Stiefel--Whitney class on the final three-manifold. A bundle
isomorphism over the identity intertwines the point and
surface operators. By the third surgery calculation above
we now have the meridional sutures in $J$. The stabilized representatives miss the
positive bypass arcs, so the local suture changes leave their
relative classes unchanged. The bands on the temporary
handles leave relative gradings unchanged, as shown above.
The boundary is connected. Hence \cite[Proposition~4.7(3)]{TY}
gives the stated translation for the $S_i$, and linearity on
differences gives it for every prescribed collection.
For $P=\varnothing$ choose the origins so that the positive
homology has the prescribed degrees of the drilled group.
Use that identification to label its lines throughout the
transfer.

\subsection{Partial fillings}\label{app:fillings}

\begin{proof}[Proof of Lemma~\ref{special}]
Before choosing the twists, take the union of the prescribed
lists for all $J$ and include the dual surfaces $S_i$ of
Section~\ref{subsec:coordinates}. For $i\in J$ the induced
$S_i$ remains dual to $m_i$ after filling the other meridians,
since its pairings with the retained meridians do not change.

Choose one contraction of the all-positive complex onto its
homology in the simultaneous gradings and extend it over
$\bbc[u_i\mid i\in\mathcal R]$. Each negative choice at $i$
lowers $\ell_i$ by one and preserves the other coordinates,
by Section~\ref{subsec:mixing}. Hence, ignoring the degrees
of the variables, every perturbation term strictly lowers
$\sum_i\ell_i$, whereas the contracting homotopy preserves
it. This sum takes only finitely many values on the vertex
groups. Thus the perturbation series are polynomials before
any specialization \cite[Remark~8.2]{BLSY}.

Write $d$ for the positive differential,
$\delta=D-d$ and $\iota,\pi,H$ for the contraction, with
$\pi\iota=1$, $dH+Hd=\iota\pi-1$ and
$H\iota=\pi H=H^2=0$. Put
$$
 B=(1-\delta H)^{-1}\delta=\delta(1-H\delta)^{-1}.
$$
Then $dB+Bd+B\iota\pi B=0$, as is seen by multiplying on
the left by $1-\delta H$ and on the right by $1-H\delta$.
The result is $d\delta+\delta d+\delta^2=0$. Consequently
$\pi B\iota$ squares to zero. Substitution gives a contraction
for $D$ onto this differential with maps
$$
 \iota+HB\iota,\qquad \pi+\pi BH,\qquad H+HBH .
$$
These are the formulas of \cite[Lemma~3.6]{BLSY}. The contraction
identities persist under any specialization.

\smallskip
\noindent\emph{The sign of the domain.}
We verify \eqref{relative-tangle} directly, with the order of
the attaching systems in Section~\ref{sec:region} and the
boundary pairing in Section~\ref{subsec:coordinates}.
Compare \cite[Lemma~9.9]{BLSY}.
Write $e_p(\bmx)=\ind{p}{\bmx}$. Since the doubled degree
at $\Delta_p$ is $1-2e_p(\bmx)$, the difference of the half
degrees of $\bmx$ and $\bmy$ is $e_p(\bmy)-e_p(\bmx)$.

Orient $\Delta_p$ with normal from the lower $\beta$ ball
to the upper $\alpha$ ball. Let $\Gamma$ be the oriented
boundary of $E_{\bmx\bmy}$ on the attaching graph. At the
terminal point of a $\beta$ segment it passes from the
$\beta$ ball to the $\alpha$ ball, and at the initial point
it passes in the opposite direction. The signed number of
passages through $\Delta_p$, counted with multiplicities,
is therefore $e_p(\bmy)-e_p(\bmx)$.

The positive boundary of a region goes around its marked
point oppositely to the meridian of the downward arc.
Indeed, the upward normal gives the orientation of the
Heegaard surface, whereas $T_i$ points downwards. Since
$n_w=0$, in $H_1(Y)$ we have
$$
            [\Gamma]=-\sum_i b_i(\bmx,\bmy)[m_i].
$$
With the convention of Section~\ref{subsec:coordinates}
we obtain
\begin{align*}
 e_p(\bmy)-e_p(\bmx)
   &=-\sum_i b_i(\bmx,\bmy)
       \langle\operatorname{PD}[m_i],[\Delta_p,\bd\Delta_p]\rangle\\
   &=\sum_i b_i(\bmx,\bmy)(\bd\Delta_p\cdot m_i).
\end{align*}
The difference of half degrees and the last expression
are linear in the relative class of the surface. Since the
cocores span, we can replace $\Delta_p$ by $S_j$. Using
$\bd S_j\cdot m_i=\delta_{ji}$ gives
$\ell_j(\bmx)-\ell_j(\bmy)=b_j(\bmx,\bmy)$.
In particular, replacing $d_i$ by $c_i$ across the positive
bigon $B_i$ lowers $\ell_{B_i}$ by one, as in
Proposition~\ref{factor}.

Every monomial from $\bmx$ to $\bmy$ has exponent at $u_i$ equal
to $\ell_i(\bmx)-\ell_i(\bmy)$. Thus each nonzero entry of the
transferred differential is
$$
               \bd_{\bmy\bmx}\prod_i u_i^{b_i(\bmx,\bmy)}.
$$
In particular all the multiplicities of its domain are nonnegative.

Set $u_i=0$ for $i\in J$ and $u_i=1$ otherwise. This gives
$\bd[J]$. The same contraction and comparison maps specialize,
so the homology agrees with that of the specialized cube. Write
$P=\mathcal R\setminus J$ for the filling set and $\mathcal S$ for
the prescribed surfaces disjoint from the $m_i$, $i\in P$.
Their relative gradings involve only the coordinates in $J$.
We give an alternative proof of \cite[Theorem~8.7]{BLSY} for
these partial fillings. If $P=\varnothing$, the assertion
follows from Section~\ref{subsec:positive}. Otherwise we first compare
the dimensions in the $\mathcal S$-gradings up to a common
translation, using the homology of the last positive face.
We then determine the translation by parity in each
simultaneous grading.

\smallskip
\noindent\emph{Parity.}
For $i\notin J$, the positive bypass triangle and the surgery
triangle for $T_i$ in $M(J)$ have the same first two groups,
at consecutive integer twists. Their third groups are
$\SHI(M(J\cup\{i\}))$ and $\SHI(M(J))$,
respectively \cite[Section~3.1, (3.1)--(3.2)]{enhanced}.
Here and below we apply the formulas for the negatively
oriented sutured manifold to the opposite pair, so that the
maps on our groups point forward. In an exact triangle the sum of the three dimensions is even. Since $M$ is
the sutured ball, \cite[Remark after Definition~7.10]{KM} gives
$$
              \dim\SHI(M(J))\equiv1\pmod2
              \qquad\text{for every }J.
$$
In particular $\dim X$ is odd, by taking $J=\mathcal R$.
Thus $H(X,\bd[J])$ is nonzero for every $J$.

\smallskip
\noindent\emph{The single filling.}
We give an alternative proof of the short exact sequence needed
from \cite[Section~8.2]{BLSY}. First fix one direction and write
$A_n$ for the group at twist $n$, $p_n^\pm$ for its bypass maps
to $A_{n+1}$ and $B$ for the filled group. Allow arbitrary choices
of integer, drilled or filled sutures in the other directions.
The arc in the filled manifold has order one in relative homology.
Indeed its underlying manifold is a ball with some arcs removed,
with $H_2=0$ and free $H_1$. The other band sums and twists are
disjoint from the two bands in this direction. We can therefore
apply \cite[Section~3.1]{enhanced} to this single arc.

In the surgery triangle and the two bypass comparisons of
\cite[Lemma~3.6 and Remark~3.7]{enhanced} we have
$$
 A_n\longrightarrow A_{n+1}\xrightarrow{F_{n+1}} B
             \xrightarrow{G_n} A_n,\qquad
 p_n^\pm G_n\doteq G_{n+1},\qquad F_{n+1}p_n^\pm\doteq F_n .
$$
Here $F_n$ is the contact two-handle map and $\doteq$ denotes
equality up to a nonzero scalar. Order the two bypasses by their
shifts in the half grading of the dual surface. After translating
the target degree, the shifts are zero and one. For large $n$
there is a cut $k$ such that the first map is an isomorphism
below $k$ and the second is an isomorphism at and above $k$,
as recalled below.

Every combination with both coefficients nonzero is injective.
If the lowest degree of a nonzero vector is below $k$, the map
of shift zero detects its lowest component. Otherwise the map
of shift one detects its highest component. By the relations
for $G_n$, one such combination kills $G_n$. Thus $G_n=0$ and
$F_{n+1}$ is onto. Applying the same argument at $n-1$ gives
surjectivity of $F_n$.

For exactness in \eqref{eq:one-filling} we must also choose
the coefficients to agree with the fixed filling map. Write
$F_{n+1}p_n^\pm=c_\pm F_n$, where $c_\pm\in\bbc^\times$.
Then
$$
 F_{n+1}(a p_n^++b p_n^-)=(ac_++bc_-)F_n .
$$
Take $a=c_-$ and $b=-c_+$. The image lies in $\ker F_{n+1}$
and has dimension $\dim A_n=\dim\ker F_{n+1}$ by injectivity
and the surgery triangle. This proves \eqref{eq:one-filling}.
If $B\ne0$, surjectivity of $F_n$ shows that the ratio $a:b$
is forced.

\smallskip

\noindent\emph{Several fillings.}
Keep the meridional sutures in $J$ and use integer twists in $P$.
Write $A_v$ for the group at $v$ and $p_{i,v}^\pm$ for the bypass
maps to $A_{v+i}$, where $v+i$ changes the $i$th bit from zero to
one. Take all twists large enough for \eqref{eq:one-filling} also
at their predecessors and after any subset of fillings. The
uniformity follows from the bounds below. Filling the integer
directions gives a surjection
$t_v\colon A_v\to\SHI(M(J))$, nonzero by parity. The handles
are disjoint, so the maps commute up to units
\cite[Lemma~3.14 and Theorem~6.2(1)]{Li}. Filling $i$ first gives
$$
 t_{v+i}p_{i,v}^\epsilon\doteq t_v,\qquad
 t_{v+i+j}p_{j,v+i}^\delta p_{i,v}^\epsilon\doteq t_v\ne0
 \quad(i\ne j).
$$
This gives an alternative proof of the nonvanishing used in
Step~III of \cite[Proposition~8.22]{BLSY} in our setting, for
either choice of each sign. The identification of the two edges with the bypasses uses
only the surgeries and the marked change of closure in
Section~\ref{subsec:closure}, independently of the filling maps.

\smallskip
\noindent\emph{The two ranges of isomorphisms.}
Return to the original cube with all directions integral and take
all base twists equal to $n$. For $i\in P$ put $x_i=-\ell_i$.
In this coordinate the positive map preserves
the index and the negative map raises it by one. Both preserve
the other $x_j$ and the $\mathcal S$-gradings. There is a set $K_i$
of at least $n-O(1)$ consecutive integers such that, for any
$k_i\in K_i$, on every $i$-edge we have isomorphisms
$$
 \begin{array}{lll}
 p_i^+\colon A_v(x_i=s)\longrightarrow A_{v+i}(x_i=s)
      &\text{for}&s<k_i,\\
 p_i^-\colon A_v(x_i=s)\longrightarrow A_{v+i}(x_i=s+1)
      &\text{for}&s\ge k_i .
 \end{array}
$$
Here and below the constants are independent of $n$.

Indeed, $S_i$ has one strand across the $i$th annulus. In the
notation of \cite[Lemma~3.3, Remark~3.4 and Lemma~3.5]{enhanced},
with $q=1$, the two shifts are the changes of $i_{\min}$ and
$i_{\max}$ from $n$ to $n+1$. If $\tau_n$ is $0$ or
$-1$ according to the stabilizing choice there, the closed
surface at twist $n$ has Euler characteristic $c-n+\tau_n$
for a fixed $c$. Thus
$$
 i_{\min}^n=\tfrac12(c-n+\tau_n)-\tau_n,\qquad
 i_{\max}^n=-\tfrac12(c-n+\tau_n).
$$
The width increases by one at each twist
and the shifts differ by one. The map with the smaller shift
is invertible below $P_n$ and the one with the larger shift above
$\rho_n$, where
$$
 i_{\max}^n-i_{\min}^n=n+O(1),\qquad
 P_n=i_{\min}^n+n+O(1),\qquad \rho_n=i_{\max}^n-n .
$$
In this indexing every integer $k$ with $\rho_n<k\le P_n$
is a cut. The interval has length $n+O(1)$. In the $x_i$
coordinate the smaller shift belongs to $p_i^+$, by
Section~\ref{subsec:mixing}. Reversing the grading reverses
both the order of the shifts and the ends of the interval.
Translate the target index to make the smaller shift zero.
In this coordinate the support at twist $n+1$ and the
allowed cuts lie in a common interval of length $n+O(1)$.

We explain why the same cut works on all parallel edges.
First consider the bounds for an individual edge. The other
band sums are made off the $i$th bypass picture and are the
same at all three vertices of each triangle. The surface
$S_i$ misses the other twisting annuli. Thus their twists
add no intersections with $\bd S_i$, and the bands add only
a bounded number, independent of the twist parameters.
Any necessary common stabilization can be made off the
bypass picture. The grading bounds for the third terms are
therefore uniform by \cite[Proposition~4.7(5)]{TY}. The
same argument applies after any subset of fillings, using
the induced dual surface. There are only finitely many
choices of drilled and filled directions. This gives the
individual ranges used in the single filling argument,
without requiring a common cut.

Now fix the $i$th bit and use the same stabilization of
$S_i$ throughout that face. A transverse bypass preserves
this surface grading by \cite[Proposition~2.13]{enhanced}.
It also preserves $x_i$. Since the bypass map is nonzero
by the preceding filling argument, evaluating on any
homogeneous vector with nonzero image shows that the two
origins differ by the same constant at its ends. The face
is connected, so there is one such constant on each of
the source and target faces. The positive $i$-edges have
shift zero in $x_i$, fixing the relative translation of
these faces.

Write $[L_v,U_v]$ for the integer interval of cuts on the
edge starting at $v$, in the common $x_i$ coordinate.
Only the bounded terms from the bands and stabilizations
can vary with the transverse bits. Hence the $L_v$ differ
by $O(1)$, and so do the $U_v$. We may take
$$
 K_i=[\max_v L_v,\min_v U_v]\cap\bbz,
             \qquad |K_i|=n+O(1).
$$
Homogeneity gives the same isomorphisms on the remaining
simultaneous summands. After a filling we may choose a new
cut for the resulting geometric edge.

\smallskip

\noindent\emph{The last positive face.}
Filter the specialized cube by the number of ones in $P$.
At $e\in\{0,1\}^P$ the first page is the homology $V_e$ of the
entire positive $J$-face with the $P$ coordinates fixed at $e$.
Its differential in direction $i\in P$ is the sum of the two
maps on face homology induced by the positive and negative
choices at $i$. Indeed, the terms changing only $i$ among the
$P$ coordinates give a map of the two face complexes. Its two
parts are separately chain maps since they have different
$x_i$-shifts. Filter each part by the number of ones in $J$.
On the associated graded we have just the individual signed
$i$-edges. Filtered comparison therefore gives the same two
ranges of isomorphisms on $V_e$.

Choose $k_i\in K_i$ for each $i\in P$. We claim that the homology
of this page is concentrated at $e=\mathbf1$ and is represented by
$$
                    V_{\mathbf1}(x_i=k_i,\ i\in P).
$$
Fix $i$. The part $x_i\ge k_i$ is a subcomplex since no
edge lowers $x_i$. Filter the quotient first by the other
bits and then by $x_i$, using decreasing filtrations. Only
the positive $i$-edges survive on the associated graded.
They are isomorphisms for $x_i<k_i$, so the quotient is
acyclic. In the subcomplex fix the other bits. The sum of
the two maps is injective since the highest nonzero source
component has a nonzero image one degree higher. Every target
vector is congruent modulo the image to a vector of degree $k_i$.
Indeed, starting at the highest degree, subtract images using
the inverse of the negative map. Uniqueness follows by the same
highest degree argument. This calculation works for any nonzero
coefficients of the two maps.

The target summands with $x_i=k_i$ form a subcomplex since the
other edges preserve $x_i$. Filtering by the other bits shows that
its inclusion induces an isomorphism on homology. Repeating for
each $i$ proves the claim. The original filtration now has only
one nonzero column, so there are no further differentials. Thus
every choice of the $k_i$ gives the same $\mathcal S$-graded
dimensions as $H(X,\bd[J])$. In particular every such simultaneous
summand of $V_{\mathbf1}$ is nonzero.

\smallskip
\noindent\emph{Identifying the graded summand.}
Let $W$ be the instanton group with meridional sutures in $J$
and twists $n+1$ in $P$. The positive face calculation in
Section~\ref{subsec:positive} identifies $V_{\mathbf1}$ with $W$
up to a single translation of the simultaneous gradings for
$\mathcal S$ and the $S_i$, $i\in P$. We need no identification
of a negative map on face homology.

Now fill the directions in $P$ one at a time. At each step
\eqref{eq:one-filling} identifies the filled group with the
cokernel of $a p_i^++b p_i^-$, where $a,b\ne0$.
The same two-term calculation shows that $F_i$ restricts to an
isomorphism on the target summand at any allowed cut for this
geometric edge. It preserves the gradings for $\mathcal S$ and
the other unfilled $S_j$ up to translation. Indeed these surfaces
miss $m_i$. Use representatives off its attaching annulus and
make any necessary admissible stabilizations away from the feet.
The induced surfaces miss the cocore, so \cite[Lemma~3.9]{enhanced}
applies. The remaining meridians form a basis after filling, and
the pairings with them have not changed. Thus the induced $S_j$
still represent the dual classes. Returning to the chosen
representatives changes only the origins by
\cite[Proposition~4.7(3)]{TY}.

We check that the cuts on the two sides can be matched. In the
current group the $n-O(1)$ candidate values of $x_i$ coming from
$K_i$ are distinct and all occur, since every tuple of candidates
gives a nonzero summand. Use the integer target index of the
geometric edge, with the same sign convention as $x_i$. The
translation to this index is integral since it matches nonzero
summands. Its support and the $n-O(1)$ allowed cuts for this
edge lie in a common interval of length $n+O(1)$. Thus all
but a bounded number of candidates are allowed cuts. Choose one
and restrict $F_i$ to the entire summand at this value of $x_i$.
This is a graded isomorphism for all the remaining coordinates
at once. In particular the choice of cut is independent of
their values. Every tuple of the remaining candidates still
occurs, with a single translation of the remaining coordinates. Induction identifies
the graded dimensions of $H(X,\bd[J])$ with those of $\SHI(M(J))$
up to a single translation in the $\mathcal S$-gradings.

\smallskip
\noindent\emph{Fixing the origins.}
We compare the two triangles at the beginning of the proof
in each simultaneous $\mathcal S$-grading. Suppose that the
arcs indexed by $J'$ have been drilled, where
$J\subseteq J'\subseteq\mathcal R$, and that $i\notin J'$.
Keep the surfaces off a thin annulus about $m_i$. Their
boundaries miss the bypass disks and the attaching circle of
the filling. First use admissible representatives, making
a common stabilization if needed as described below.

Write $A_n,A_{n+1}$ for the two integer terms, $B_{\rm dr}$
for the third term of the positive bypass triangle and
$B_{\rm fill}$ for the filled group. Use the surfaces before
retracting the bands. By \cite[Proposition~2.13]{enhanced}
each map of the bypass triangle preserves each surface grading.
The same is true of the first map in \eqref{eq:one-filling},
since both bypasses preserve the gradings, and of the second
map by \cite[Lemma~3.9]{enhanced}. Thus both sequences restrict
to exact sequences on the simultaneous summands. For each
degree $\lambda$ we obtain
$$
 \dim (B_{\rm dr})_\lambda
 \equiv \dim (A_n)_\lambda+\dim (A_{n+1})_\lambda
 \equiv \dim (B_{\rm fill})_\lambda\pmod 2 .
$$

We check that undoing the band sums shifts both sides of
this congruence by the same vector. The resulting groups are
$\SHI(M(J'\cup\{i\}))$ and $\SHI(M(J'))$, respectively.
In \cite[Figures~3 and~6]{BLSY} the positive third suture has a meridian and two returning arcs,
one at either end of the annulus. Cutting along the meridian and
capping in the filling gives the same two returning arcs, without
the meridian. Retract the two fingers along the bands in the
common part of the boundary. Choose the band feet away from the
existing suture intersections, retaining a mark on each
boundary component throughout. Indeed each component meets a
suture by weak admissibility, and none of these intersections
is on a meridian to be filled. Make any necessary stabilization
at one of the retained marks with the same sign in all the
terms. A closed component needs no stabilization.

If a surface crosses a band, pull its boundary back by
the retraction isotopy. The change in its rotation number is the
same on the two sides. Indeed the isotopies are supported in
the same two strips, where the oriented sutures and the surface
boundaries agree. On each strip compute the difference of the
two winding numbers in a common trivialization. The old and
new arcs coincide near the ends, so a change of trivialization
makes equal contributions to the two winding numbers. Outside
the strips the contributions cancel. Thus the grading shifts
agree by \cite[Proposition~4.7(3)]{TY}. This works separately
for each surface, since the maps preserve each of the gradings
and hence their simultaneous summands.

Drilling the arcs in $P$ successively, we conclude that the
dimensions of $\SHI(M(\mathcal R))$ and $\SHI(M(J))$ agree
modulo two in each prescribed grading. The all-positive
identification gives the former as the graded dimensions of $X$.
Passing to homology preserves their parities, so for every
simultaneous degree $\lambda$ we have
$$
 \dim H(X,\bd[J])_\lambda\equiv
             \dim\SHI(M(J))_\lambda\pmod2 .
$$
This function modulo two has finite nonempty support since $\dim X$
is odd. No nonzero translation fixes it. This proves the equality
with the indicated origins. There are only finitely many sets
$J$ and prescribed surfaces, so a single sufficiently large $n$
works throughout.
\end{proof}

\subsection{Elementary bigons and rectangles}\label{app:small}

\begin{proof}[Proof of Lemma~\ref{small}]
Let $R=E_{\bmx\bmy}$ and $J=\mathcal R\setminus\{R\}$.
We prove the local assertion of
\cite[Lemmas~10.4--10.5]{BLSY} by counting the generators
determined by their crossings away from the corners of $R$.
For a related count for polygons, see
\cite[Lemma~9.3 and the proof of Proposition~9.1]{Jia}.

For each subset $\sigma$ of the crossings away from the
corners let $X_\sigma$ be spanned by the generators whose
crossings away from the corners are exactly $\sigma$.
By Lemma~\ref{special}(i) and the definition of $\bd[J]$,
every contributing domain is supported on $R$. Its boundary
has no endpoints away from the corners, so $\bd[J]$ preserves
$X_\sigma$.

There are at most two ways to complete $\sigma$. In a bigon
we can use either corner if both circles are unmatched.
In a rectangle the corners match two distinct $\alpha$
circles with two distinct $\beta$ circles. There are two
matchings if all four circles are unmatched, and at most
one completion otherwise. Let $s$ count the $\sigma$ with
exactly one completion. The differential vanishes on each
of these lines, so
$$
                  \dim H(X,\bd[J])\ge s.
$$

We bound $\dim\SHI(M(J))$ in the other direction. Cut along
the crossing disks away from the corners, using $-\Delta_p$
at the crossings of $\sigma$ and $\Delta_p$ at the others.
Since $R$ is elementary, these disks miss the filling
annulus. Thus cutting commutes with filling and each disk
still has four marks. On either manifold the disk degrees
lie in $\{-1,1\}$. The top degree of the signed union
requires degree one on each oriented disk, so the cut
manifold gives precisely the summand for $\sigma$
\cite[Proposition~4.7(1)--(2),(4)--(6)]{TY}. These
summands exhaust the group on each side. Before filling,
the summand for $\sigma$ has dimension $\dim X_\sigma$
by Section~\ref{subsec:coordinates}.

The uncut corner handles join two balls by two edges or
four balls in a cycle. They give a solid torus, and the
other components are balls. The face suture goes once
around the cycle, so it is a longitude. Filling removes
this suture and turns the torus into a ball. If the filled
summand is nonzero, every ball has one suture and the
summand is one-dimensional \cite[Lemma~2.9]{BLSY}. Before
filling, the unchanged balls were therefore product balls
and the torus had exactly two sutures. The other suture is
parallel to the longitude since together they bound the
positive region. This torus is the product of an annulus
with an interval. Hence the summand before filling also
has dimension one \cite[Remark after Definition~7.10]{KM}.

Thus only the $s$ choices with one completion can contribute
after filling. Summing over all $\sigma$ and applying only
the ungraded equality of Lemma~\ref{special}(ii), we obtain
$$
       s\le\dim H(X,\bd[J])=\dim\SHI(M(J))\le s.
$$
The one-dimensional complexes account for all the homology.
The generators $\bmx,\bmy$ agree away from the corners, so
they span a two-dimensional summand. It must be acyclic.
Since $E_{\bmy\bmx}=-R$, positivity rules out the reverse
entry. Hence $\bd_{\bmy\bmx}\ne0$.
\end{proof}

\begingroup
\small
\raggedright

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt minus 1pt}

\bibitem{BLSY}
 John~A.~Baldwin, Zhenkun~Li, Steven~Sivek and Fan~Ye.
 \newblock A spectral sequence from knot Floer homology to instanton knot homology.
 \newblock Preprint, \arxiv{2612.26867v1}, 2026.

\bibitem{BLYdiagram}
 John~A.~Baldwin, Zhenkun~Li and Fan~Ye.
 \newblock \href{https://www.cambridge.org/core/journals/compositio-mathematica/article/sutured-instanton-homology-and-heegaard-diagrams/520260613F9E553DE333E9F17A8C66C2}{Sutured instanton homology and Heegaard diagrams}.
 \newblock {\em Compositio Mathematica}, Volume 159, Issue 9, 1898--1915, 2023.
 \arxiv{2011.09424}.

\bibitem{BSnat}
 John~A.~Baldwin and Steven~Sivek.
 \newblock Naturality in sutured monopole and instanton homology.
 \newblock {\em Journal of Differential Geometry}, Volume 100, Issue 3, 395--480, 2015.
 \arxiv{1305.4156v3}.

\bibitem{BScontact}
 John~A.~Baldwin and Steven~Sivek.
 \newblock Instanton Floer homology and contact structures.
 \newblock {\em Selecta Mathematica}, Volume 22, Issue 2, 939--978, 2016.
 \arxiv{1405.3278}.

\bibitem{BS}
 John~A.~Baldwin and Steven~Sivek.
 \newblock Khovanov homology detects the trefoils.
 \newblock {\em Duke Mathematical Journal}, Volume 171, Issue 4, 885--956, 2022.
 \arxiv{1801.07634v2}.

\bibitem{BV2790}
 John~A.~Baldwin and David~Shea~Vela-Vick.
 \newblock A note on the knot Floer homology of fibered knots.
 \newblock {\em Algebraic \& Geometric Topology}, Volume 18, 3669--3690, 2018.

\bibitem{BLY}
 Deeparaj~Bhat, Zhenkun~Li and Fan~Ye.
 \newblock Instanton $2$-torsion and fibered knots.
 \newblock Preprint, \arxiv{2512.24206v1}, 2025.

\bibitem{BW3113}
 Fraser~Binns and Shunyu~Wan.
 \newblock The next-to-top term of the knot Floer homology of some non-fibered knots.
 \newblock Preprint, \arxiv{2608.03900v1}, 2026.

\bibitem{Jia}
 Hui~Jia.
 \newblock On the spectral sequence from sutured Floer homology to sutured instanton homology.
 \newblock Preprint, \href{https://hexagonmath.org/2612.04421v2}{\texttt{hexagon:2612.04421v2}}, 2026.

\bibitem{J1247}
 Andr\'as~Juh\'asz.
 \newblock Holomorphic discs and sutured manifolds.
 \newblock {\em Algebraic \& Geometric Topology}, Volume 6, 1429--1457, 2006.

\bibitem{KM}
 Peter~B.~Kronheimer and Tomasz~S.~Mrowka.
 \newblock Knots, sutures, and excision.
 \newblock {\em Journal of Differential Geometry}, Volume 84, Issue 2, 301--364, 2010.
 \arxiv{0807.4891v2}.

\bibitem{KMorient}
 Peter~B.~Kronheimer and Tomasz~S.~Mrowka.
 \newblock Khovanov homology is an unknot-detector.
 \newblock {\em Publications Math\'ematiques de l'Institut des Hautes \'Etudes Scientifiques}, Volume 113, 97--208, 2011. \arxiv{1005.4346}.

\bibitem{Li}
 Zhenkun~Li.
 \newblock Gluing maps and cobordism maps in sutured monopole and instanton Floer theories.
 \newblock {\em Algebraic \& Geometric Topology}, Volume 21, 3019--3071, 2021.
 \arxiv{1810.13071v3}.

\bibitem{LiK}
 Zhenkun~Li.
 \newblock Knot homologies in monopole and instanton theories via sutures.
 \newblock {\em Journal of Symplectic Geometry}, Volume 19, Issue 6, 1339--1420, 2021.
 \arxiv{1901.06679v6}.

\bibitem{enhanced}
 Zhenkun~Li and Fan~Ye.
 \newblock An enhanced Euler characteristic of sutured instanton homology.
 \newblock {\em International Mathematics Research Notices}, Volume 2024, Issue 4, 2873--2936, 2024.
 \arxiv{2107.10490v2}.

\bibitem{LYlarge}
 Zhenkun~Li and Fan~Ye.
 \newblock $SU(2)$ representations and a large surgery formula.
 \newblock Preprint, \arxiv{2107.11005v2}.

\bibitem{LY1}
 Zhenkun~Li and Fan~Ye.
 \newblock Knot surgery formulae for instanton Floer homology I: The main theorem.
 \newblock {\em Geometry \& Topology}, Volume 29, Issue 5, 2269--2342, 2025.
 \arxiv{2206.10077v3}.

\bibitem{LY2}
 Zhenkun~Li and Fan~Ye.
 \newblock Knot surgery formulae for instanton Floer homology II. Applications.
 \newblock {\em Mathematische Annalen}, Volume 391, 6291--6371, 2025.
 \arxiv{2209.11018v2}.

\bibitem{LYtorsion}
 Zhenkun~Li and Fan~Ye.
 \newblock $2$-torsion in instanton Floer homology.
 \newblock {\em Advances in Mathematics} {\bf 472} (2025), Paper No.~110289.
 \arxiv{2405.16252v2}.

\bibitem{TY}
 Longke~Tang and Fan~Ye.
 \newblock Eigendecomposition for instantons via infinity-category.
 \newblock Preprint, \arxiv{2611.30364v1}, 2026.

\bibitem{W}
 Jiajun~Wang.
 \newblock On the top and next-to-top terms of knot Floer homology.
 \newblock Preprint, \arxiv{2612.31249v1}, 2026.

\bibitem{Ye}
 Fan~Ye.
 \newblock An infinity-categorical TQFT from instantons.
 \newblock Preprint, \arxiv{2606.29902v2}, 2026.

\end{thebibliography}
\end{document}